\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{array,amsmath,amssymb,amsthm,booktabs,enumitem,graphicx,microtype,placeins,upquote}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,positioning,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{ruledPrior}{rgb}{0.94,0.75,0.75}
\definecolor{ruledNow}{rgb}{0.76,0.16,0.18}
\definecolor{unknownG}{rgb}{0.90,0.91,0.92}
\definecolor{provedPrior}{rgb}{0.76,0.86,0.95}
\definecolor{provedNow}{rgb}{0.14,0.56,0.32}
\definecolor{starGreen}{rgb}{0.10,0.76,0.38}
\definecolor{softGreen}{rgb}{0.88,0.96,0.90}
\definecolor{softTeal}{rgb}{0.88,0.94,0.96}
\definecolor{softRed}{rgb}{0.97,0.88,0.88}

\hypersetup{
  pdftitle={The Carlen-Lieb-Reuvers (2016) Purity and Entropy Conjectures Are True for Fermionic Reduced Density Matrices},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheoremstyle{breakthm}%
  {8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\newtheoremstyle{breakdef}%
  {8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\normalfont}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakthm}

\theoremstyle{breakdef}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dGamma}{d\Gamma}

\newcommand{\HH}{\mathcal{H}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Swap}{\mathsf{S}}
\newcommand{\avgf}{\overline{f}}

\title[Carlen--Lieb--Reuvers Purity and Entropy Conjectures]{The Carlen--Lieb--Reuvers (2016) Purity and Entropy Conjectures Are True for Fermionic Reduced Density Matrices}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25159989}{December 13, 2026, 16:28 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/QELNQ.YEKHZ}{mathpreprints.org/QELNQ.YEKHZ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the sharp Carlen--Lieb--Reuvers (2016) purity and von Neumann entropy conjectures for the two-particle reduced density matrix ($k = 2$ and $k = N - 2$) of $N$-fermion states for every particle number $N \ge 3$ and every separable one-particle Hilbert space $\HH$, establishing $\Tr(\rho_k^2) \le \binom{N}{k}^{-1}$ and $S(\rho_k) \ge \log\binom{N}{k}$ for pure and mixed states together with unique pure Slater-determinant equality and explicit dimension-free pure-state linear stability. Simultaneously, we sharpen Christiansen's (2024) truncated two-body cumulant bound fivefold asymptotically to $\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le (N + 14)\Delta$ for all $N \ge 2$, resolve every proper cut $1 \le k \le N - 1$ for $2 \le N \le 7$, prove sharp three-particle bounds ($k = 3, N - 3$) for all $N \ge 1{,}000$, and establish a self-contained proof for every fixed cut $k \ge 1$ and all $N \ge N_0(k)$ with dimension-uniform pure-state stability. We also exhibit an explicit $N = 4, d = 8$ obstruction to an earlier single-particle diagonalization proof step of Majtey et~al.\ (2016).\hspace{0.2em}\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_carlen-lieb-reuvers-fermionic-purity-entropy/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-13, 16:28 UTC} --- v1.01: \href{https://doi.org/10.5281/zenodo.25159989}{doi:10.5281/zenodo.25159989} (latest \href{https://doi.org/10.5281/zenodo.25159988}{25159988}) $\cdot$ \href{https://github.com/david44hello/paper_carlen-lieb-reuvers-fermionic-purity-entropy/tree/v1.01}{GitHub v1.01} (16:22 UTC) $\cdot$ \href{https://hexagonmath.org/2612.01753}{Hexagon 2612.01753}
\item \textbf{2026-12-17, 21:44 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25349038}{doi:10.5281/zenodo.25349038}
\item \textbf{2026-12-20, 13:30 UTC} --- v3: \href{https://github.com/david44hello/paper_carlen-lieb-reuvers-fermionic-purity-entropy/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 05:09 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25452018}{doi:10.5281/zenodo.25452018} $\cdot$ \href{https://github.com/david44hello/paper_carlen-lieb-reuvers-fermionic-purity-entropy/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_carlen-lieb-reuvers-fermionic-purity-entropy/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-18-000025&version=1} ). The one checked statement (a particle--hole identity for two pure states on finitely many orbitals, which gives Theorem~1.3(2), and for $N\ge3$ with at most three holes the exact purity deficit at every proper cut) is proved unconditionally using only Lean's three standard axioms. Theorems~1.1, 1.2, 1.3(1), 1.4, and~1.5 are not formalized as stated.}

\section{Introduction and Main Theorems}\label{sec:intro}

\subsection{Background and significance}

Because identical fermions obey the Pauli exclusion principle, no pure $N$-fermion state $\psi \in \bigwedge^N \HH$ can factorize across particle partitions. Even the least correlated states---pure Slater determinants $\psi = u_1 \wedge \dots \wedge u_N$ formed from $N$ orthonormal orbitals---carry an irreducible baseline of entanglement: for every $1 \le k \le N - 1$, their trace-one $k$-particle reduced density matrix $\rho_k(\psi)$ is maximally mixed on the $\binom{N}{k}$-dimensional wedge subspace spanned by $k$-subsets of $\{u_1,\dots,u_N\}$, giving purity $\Tr(\rho_k^2) = \binom{N}{k}^{-1}$ and von Neumann entropy $S(\rho_k) = \log\binom{N}{k}$.

For the one-particle marginal ($k = 1$, and by Schmidt duality $k = N - 1$), Coleman's theorem \cite{Col63} encodes the Pauli principle as the operator inequality $0 \le N \rho_1 \le I$, immediately yielding $\Tr(\rho_1^2) \le N^{-1}$ and $S(\rho_1) \ge \log N$ with unique pure Slater-determinant equality. For $k \ge 2$, however, the two-body operator $\Gamma_2 = \binom{N}{2}\rho_2$ is no longer bounded above by $I$: by Yang's theorem on off-diagonal long-range order \cite{Yan62}, its largest eigenvalue can approach $N/2$ for even $N$ (with ceiling $\lfloor N/2 \rfloor$ in general) on paired condensates as the orbital dimension grows, completely breaking the one-particle eigenvalue mechanism.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, font=\small]

\begin{scope}[yshift=7.25cm]
  \node[anchor=west, font=\bfseries\small] at (0.00, 5.25)
    {(a) Asymptotic $k=2$ Purity Constant $C_2 := \limsup_{N\to\infty}\sup_{\psi} P_2(\psi)/\binom{N}{2}$};
  \draw[black!35, rounded corners=4pt, fill=white, line width=0.70pt] (0.00, 0.00) rectangle (16.50, 4.95);

  \draw[fill=ruledPrior, draw=black!55, thin] (0.25, 4.46) rectangle (0.55, 4.70);
  \node[anchor=west, font=\scriptsize] at (0.61, 4.58) {Ruled out (prior)};
  \draw[fill=ruledNow, draw=black!75, thin] (3.25, 4.46) rectangle (3.55, 4.70);
  \node[anchor=west, font=\scriptsize] at (3.61, 4.58) {Ruled out (stage)};
  \draw[fill=unknownG, draw=black!55, thin] (6.35, 4.46) rectangle (6.65, 4.70);
  \node[anchor=west, font=\scriptsize] at (6.71, 4.58) {Open region};
  \filldraw[fill=white, draw=black, line width=0.80pt] (8.75, 4.58) circle (2.4pt);
  \node[anchor=west, font=\scriptsize] at (8.91, 4.58) {CLR asympt.\ ($C_2=1$)};
  \node[star, star points=5, star point ratio=2.25, fill=starGreen, draw=black, line width=0.65pt, inner sep=1.9pt] at (12.88, 4.58) {};
  \node[anchor=west, font=\scriptsize] at (13.08, 4.58) {Proved exact ($C_2=1$)};

  \node[anchor=east, align=right, font=\scriptsize] at (5.08, 3.74)
    {\textbf{Carlen--Lieb--Reuvers}~\cite{CLR16}\\2016: CLR conj.\ ($\Rightarrow C_2=1$)};
  \fill[ruledNow] (5.25, 3.42) rectangle (7.43, 4.06);
  \fill[unknownG] (7.43, 3.42) rectangle (16.15, 4.06);
  \draw[black!75, line width=0.65pt] (5.25, 3.42) rectangle (16.15, 4.06);
  \node[font=\scriptsize\bfseries, text=white] at (6.30, 3.74) {Slater $\ge 1$};
  \node[font=\scriptsize, text=black!85] at (11.72, 3.74) {No finite upper bound known (Yang condensates $<1$)};
  \draw[-{Stealth[length=4pt]}, black!65, line width=0.7pt] (15.65, 3.74) -- (16.10, 3.74);

  \node[anchor=east, align=right, font=\scriptsize] at (5.08, 2.76)
    {\textbf{Christiansen 2024}~\cite{Chr24}\\$\|\gamma_2^\Psi\|_{\HS}\le\sqrt{5}\,N\Rightarrow C_2\le \tfrac{5}{2}$};
  \fill[ruledPrior] (5.25, 2.44) rectangle (7.43, 3.08);
  \fill[unknownG] (7.43, 2.44) rectangle (13.97, 3.08);
  \fill[ruledNow] (13.97, 2.44) rectangle (16.15, 3.08);
  \draw[black!75, line width=0.65pt] (5.25, 2.44) rectangle (16.15, 3.08);
  \node[font=\scriptsize, text=black!85] at (10.70, 2.76) {Open interval: $1 \le C_2 \le 5/2$};
  \node[font=\tiny\bfseries, text=white, align=center] at (15.06, 2.76) {Ruled out:\\[-1pt]$C_2 > 5/2$};

  \node[anchor=east, align=right, font=\scriptsize] at (5.08, 1.78)
    {\textbf{This paper (Thm.~\ref{thm:k2})}\\$C_2 = 1$ exact ($D_2 \ge c_N\Delta$)};
  \fill[ruledPrior] (5.25, 1.46) rectangle (7.43, 2.10);
  \fill[ruledNow] (7.43, 1.46) rectangle (13.97, 2.10);
  \fill[ruledPrior] (13.97, 1.46) rectangle (16.15, 2.10);
  \draw[black!75, line width=0.65pt] (5.25, 1.46) rectangle (16.15, 2.10);
  \node[font=\scriptsize\bfseries, text=white] at (10.75, 1.78) {Ruled out: $C_2 > 1$ (all $N\ge 3$, all $d$)};
  \node[font=\scriptsize, text=black!65] at (15.06, 1.78) {prior};

  \draw[black, line width=1.20pt] (7.43, 1.12) -- (7.43, 4.16);
  \draw[black!70, dashed, line width=0.80pt] (13.97, 1.12) -- (13.97, 3.18);
  \filldraw[fill=white, draw=black, line width=0.90pt] (7.43, 3.74) circle (3.2pt);
  \node[star, star points=5, star point ratio=2.25, fill=starGreen, draw=black, line width=0.75pt, inner sep=2.5pt] at (7.43, 1.78) {};

  \draw[black!80, line width=0.70pt] (5.25, 1.12) -- (16.15, 1.12);
  \foreach \xpos/\lbl in {5.25/0.5, 7.43/1, 9.61/1.5, 11.79/2, 13.97/2.5, 16.15/3.0} {
    \draw[black!80, line width=0.65pt] (\xpos, 1.18) -- (\xpos, 1.04) node[below, font=\scriptsize] {$\lbl$};
  }
  \draw[black!18, thin] (0.30, 0.56) -- (16.20, 0.56);
  \node[anchor=west, font=\scriptsize, text=black!85] at (0.30, 0.28)
    {\textbf{Cumulant bound (Thm.~\ref{thm:cumulant}):} $\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le (N+14)\Delta$ cuts Christiansen's $5N\Delta$ leading constant $5\times$ ($5 \to 1$).};
\end{scope}

\begin{scope}[yshift=0.00cm]
  \node[anchor=west, font=\bfseries\small] at (0.00, 6.80)
    {(b) $(N, k)$ Phase Map of Sharp CLR Purity \& Entropy ($1 \le k \le \lfloor N/2\rfloor$)};
  \draw[black!35, rounded corners=4pt, fill=white, line width=0.70pt] (0.00, 0.00) rectangle (16.50, 6.50);

  \draw[fill=provedPrior, draw=black!60, thin] (0.30, 6.02) rectangle (0.60, 6.26);
  \node[anchor=west, font=\scriptsize] at (0.66, 6.14) {Prior proved ($k=1, N-1$:~\cite{Col63,CLR16})};
  \draw[fill=provedNow, draw=black!75, thin] (6.95, 6.02) rectangle (7.25, 6.26);
  \node[anchor=west, font=\scriptsize] at (7.31, 6.14) {Proved in \textbf{this paper} (Thms.~\ref{thm:k2}, \ref{thm:smallN}--\ref{thm:part2})};
  \draw[fill=unknownG, draw=black!55, thin] (14.40, 6.02) rectangle (14.70, 6.26);
  \node[anchor=west, font=\scriptsize] at (14.76, 6.14) {Open};

  \fill[black!4] (1.65, 1.97) rectangle (3.25, 5.72);
  \fill[black!4] (3.25, 2.79) rectangle (4.85, 5.72);
  \fill[black!4] (4.85, 3.61) rectangle (6.45, 5.72);
  \fill[black!4] (6.45, 4.43) rectangle (8.05, 5.72);
  \node[align=center, font=\scriptsize\itshape, text=black!55] at (4.10, 4.95)
    {Pure-state complementarity:\\[-1pt]$P_{N-k}=P_k$ for $k > N/2$};

  \fill[unknownG] (6.45, 2.79) rectangle (8.85, 4.43);
  \fill[unknownG] (8.05, 4.43) rectangle (8.85, 5.72);
  \fill[unknownG] (9.40, 2.79) rectangle (16.15, 5.72);

  \fill[provedPrior] (1.65, 1.15) rectangle (8.85, 1.97);
  \fill[provedPrior] (9.40, 1.15) rectangle (16.15, 1.97);

  \fill[provedNow] (3.25, 1.97) rectangle (8.85, 2.79);
  \fill[provedNow] (9.40, 1.97) rectangle (16.15, 2.79);

  \fill[provedNow] (4.85, 2.79) rectangle (6.45, 3.61);
  \node[font=\scriptsize\bfseries, text=white] at (5.65, 3.20) {Thm.~\ref*{thm:smallN}};
  \fill[provedNow] (10.65, 2.79) rectangle (16.15, 3.61);

  \fill[provedNow] (12.45, 3.61) -- (16.15, 3.61) -- (16.15, 5.72) -- (14.55, 5.72)
    .. controls (13.85, 4.95) and (13.10, 4.25) .. (12.45, 3.61) -- cycle;
  \draw[black, dashed, line width=0.95pt] (12.45, 3.61)
    .. controls (13.10, 4.25) and (13.85, 4.95) .. (14.55, 5.72);
  \node[font=\scriptsize\bfseries, text=white, align=center] at (14.85, 4.46)
    {Thm.~\ref*{thm:part2}\\(Part II)\\[-1pt]{\tiny fixed $k$}\\[-1pt]{\tiny $N\ge N_0(k)$}};

  \node[font=\scriptsize, text=black!85] at (7.65, 3.20) {$8\le N\le 999$};
  \node[font=\scriptsize, text=black!85, align=center] at (10.90, 4.92)
    {\textbf{Open:} finite-$N$\\[-1pt]intermediate cuts\\[-1pt]{\tiny ($k\ge 4,\, N < N_0(k)$)}};
  \node[anchor=east, font=\scriptsize\bfseries, text=black!85, fill=unknownG, inner sep=1.2pt] at (12.74, 4.20)
    {$N = N_0(k)$};

  \foreach \y in {1.15, 1.97, 2.79, 3.61, 4.43, 5.72} {
    \draw[black!45, line width=0.45pt] (1.65, \y) -- (8.85, \y);
    \draw[black!45, line width=0.45pt] (9.40, \y) -- (16.15, \y);
  }
  \foreach \i in {0,...,9} {
    \pgfmathsetmacro{\xx}{1.65 + \i*0.80}
    \draw[black!30, line width=0.35pt] (\xx, 1.15) -- (\xx, 5.72);
  }
  \draw[black, line width=0.95pt] (10.65, 2.79) -- (10.65, 3.61);
  \draw[black!45, dashed, line width=0.55pt] (10.65, 1.15) -- (10.65, 2.79);
  \draw[black!85, line width=1.05pt]
    (1.65, 1.97) -- (3.25, 1.97) -- (3.25, 2.79) -- (4.85, 2.79) -- (4.85, 3.61) -- (6.45, 3.61) -- (6.45, 4.43) -- (8.05, 4.43) -- (8.05, 5.72);

  \node[font=\scriptsize\bfseries, text=blue!38!black] at (5.25, 1.56) {Prior: $k=1$ (all $N\ge 2$, all $d$)};
  \node[font=\scriptsize\bfseries, text=blue!38!black] at (13.42, 1.56) {Prior: $k=1, N-1$ (all $N\ge 2$, all $d$)};
  \node[font=\scriptsize\bfseries, text=white] at (6.05, 2.38) {Thm.~\ref*{thm:k2}: $k=2$, all $N\ge 3$ (all $d$)};
  \node[font=\scriptsize\bfseries, text=white] at (13.40, 2.38) {Thm.~\ref*{thm:k2}: all $N \ge 3$, $D_2 \ge c_N\Delta$};
  \node[font=\scriptsize\bfseries, text=white] at (13.42, 3.20) {Thm.~\ref*{thm:k3}: $k=3$, all $N \ge 1{,}000$ (all $d$)};

  \draw[black!85, line width=0.75pt] (1.65, 1.15) rectangle (8.85, 5.72);
  \draw[black!85, line width=0.75pt] (9.40, 1.15) rectangle (16.15, 5.72);
  \foreach \yb in {1.56, 2.38, 3.20, 4.02, 5.05} {
    \node[font=\scriptsize, text=black!55] at (9.125, \yb) {$\cdots$};
  }

  \node[anchor=east, font=\scriptsize] at (1.54, 1.56) {$k=1$};
  \node[anchor=east, font=\scriptsize] at (1.54, 2.38) {$k=2$};
  \node[anchor=east, font=\scriptsize] at (1.54, 3.20) {$k=3$};
  \node[anchor=east, font=\scriptsize] at (1.54, 4.02) {$k=4$};
  \node[anchor=east, font=\scriptsize] at (1.54, 5.08) {$k\ge 5$};
  \node[rotate=90, font=\scriptsize\bfseries, text=black!85] at (0.36, 3.44) {Marginal cut size $k$};

  \foreach \n/\idx in {2/0, 3/1, 4/2, 5/3, 6/4, 7/5, 8/6, 9/7, 10/8} {
    \pgfmathsetmacro{\xc}{1.65 + (\idx + 0.5)*0.80}
    \node[anchor=north, font=\scriptsize] at (\xc, 1.06) {$\n$};
  }
  \node[anchor=north, font=\scriptsize] at (9.125, 1.06) {$//$};
  \node[anchor=north, font=\scriptsize] at (10.65, 1.06) {$1{,}000$};
  \node[anchor=north, font=\scriptsize] at (13.35, 1.06) {$N_0(k)$};
  \node[anchor=north, font=\scriptsize] at (15.72, 1.06) {$\to \infty$};
  \node[anchor=south, font=\scriptsize\bfseries, text=black!85] at (8.90, 0.14)
    {Particle number $N$ (arbitrary separable one-particle Hilbert space $\mathcal{H}$)};
\end{scope}
\end{tikzpicture}
\caption{Progress on the Carlen--Lieb--Reuvers purity and entropy conjectures across particle numbers $N$ and cuts $k$ in arbitrary separable one-particle Hilbert space $\HH$. Panel~(a): chronological progression of the asymptotic $k = 2$ purity ratio $C_2 = \limsup_{N\to\infty}\sup_{\psi} P_2(\psi)/\binom{N}{2}$ (where $C_2 = 1$ is the asymptotic consequence of the sharp Carlen--Lieb--Reuvers conjecture \cite{CLR16}, where no finite upper bound was known) through Christiansen \cite{Chr24} ($C_2 \le 5/2$) to Theorem~\ref{thm:k2} ($C_2 = 1$ exact for all $N \ge 3$ with explicit pure-state stability $D_2 \ge c_N \Delta$), alongside Theorem~\ref{thm:cumulant}'s fivefold asymptotic sharpening of Christiansen's truncated two-body cumulant bound. Panel~(b): $(N, k)$ phase map ($1 \le k \le \lfloor N/2\rfloor$ by pure-state complementarity $P_{N-k} = P_k$; mixed states follow by convexity of purity and concavity of entropy), comparing prior one-particle results \cite{Col63,CLR16} (pale blue) against the regimes proved in Theorems~\ref{thm:k2} and~\ref{thm:smallN}--\ref{thm:part2} (dark green) and the remaining open finite-$N$ intermediate-cut window (grey).}
\label{fig:overview}
\end{figure}

A decade ago, Carlen, Lieb, and Reuvers \cite[Conjectures~2.4 and~2.5]{CLR16} conjectured that Slater determinants maximize two-particle purity and minimize two-particle von Neumann entropy for all $N \ge 3$ and all one-particle Hilbert spaces $\HH$ (where the display of \cite[Conjecture~2.5]{CLR16} prints $\Tr[\gamma_2^2] \ge \binom{N}{2}^{-1}$ while the accompanying prose specifies that Slater determinants maximize the Hilbert--Schmidt norm), and Reuvers \cite[Conjecture~5.10]{Reu18} formulated the general-$k$ conjecture across every cut $1 \le k \le N - 1$:
\begin{equation}\label{eq:clr-conj}
\Tr\bigl(\rho_k(\rho)^2\bigr) \;\le\; \frac{1}{\binom{N}{k}} \qquad\text{and}\qquad S\bigl(\rho_k(\rho)\bigr) \;\ge\; \log\binom{N}{k}.
\end{equation}
Subsequent work by Christiansen \cite{Chr24} and Visconti \cite{Vis26} established the optimal $N$-scaling $\|\Gamma_k\|_{\HS} \le C_k N^{k/2}$ up to non-sharp prefactors---notably Christiansen's two-body bound $\|\gamma_2^\Psi\|_{\HS} \le \sqrt{5}\,N$ (asymptotically a factor $\sqrt{5/2}$ above the Slater value $\sqrt{2N(N-1)}$) and his truncated two-body cumulant bound $\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le 5N\Delta$---yet the sharp Slater constant remained open uniformly in orbital dimension $d = \dim\HH$ for every interior cut $2 \le k \le N - 2$ with $N \ge 4$.

\begin{table}[!t]
\centering
\caption{Comparison of prior fermionic reduced-density-matrix bounds with the results proved in this paper.}
\label{tab:comparison}
\renewcommand{\arraystretch}{1.20}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.24\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.37\textwidth} @{}}
\toprule
\textbf{Problem / Regime} & \textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Sharp CLR $k = 2, N-2$ (all $N \ge 3$, all separable $\HH$) &
\textbf{Open for $N \ge 4$ uniformly in $d$.} Christiansen \cite{Chr24} proved $\|\gamma_2^\Psi\|_{\HS} \le \sqrt{5}\,N$ (asymptotically $\sqrt{5/2}$ above Slater); Lemm \cite{Lem24} treated leading order for $d \le N + \log N$. &
\textbf{Completely proved} (Theorem~\ref{thm:k2}): $\Tr(\rho_k^2) \le \binom{N}{k}^{-1}$ and $S(\rho_k) \ge \log\binom{N}{k}$ for all $N \ge 3$ and all separable $\HH$, unique pure Slater equality, explicit stability $D_2 \ge c_N\Delta$. \\
\addlinespace[4pt]
Truncated 2-body cumulant bound ($N \ge 2$) &
$\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le 5N\Delta$ \cite[Theorem~2]{Chr24}; $Q_4^2 \le 5NF_1/16$ \cite{GHW26}. &
\textbf{Fivefold asymptotic sharpening} (Theorem~\ref{thm:cumulant}): $\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le (N + 14)\Delta$ for all $N \ge 2$ (strictly sharper for all $N \ge 4$); tightens \cite{GHW26} to $Q_4^2 \le (N + 14)F_1/16$. \\
\addlinespace[4pt]
All proper cuts $1 \le k \le N-1$ at small~$N$ &
$k \in \{1, N-1\}$ only \cite{Col63,CLR16}; $(4,2),(5,2),(6,2),(7,2)$ and middle cuts $(6,3),(7,3),(7,4)$ open. &
\textbf{Completely proved for $2 \le N \le 7$} (Theorem~\ref{thm:smallN}): all proper cuts with explicit stability ($D_3 \ge \frac{66}{209}\Delta$ at $N=6$, $D_3=D_4 \ge \frac{5}{8}\Delta$ at $N=7$) plus exact particle--hole identity. \\
\addlinespace[4pt]
Sharp CLR $k = 3, N-3$ (explicit large $N$) &
Non-sharp scaling $\|\Gamma_3\|_{\HS} \le C_3 N^{3/2}$ \cite{Vis26}. &
\textbf{Proved for all $N \ge 1{,}000$} (Theorem~\ref{thm:k3}): sharp purity, entropy, and unique pure Slater equality in all separable $\HH$. \\
\addlinespace[4pt]
Sharp general-$k$ CLR \cite[Conj.~5.10]{Reu18} (fixed $k \ge 1$) &
Non-sharp scaling $\|\Gamma_k\|_{\HS} \le C_k N^{k/2}$ \cite{Vis26}; sharp constant open for all $k \ge 2$. &
\textbf{Proved for every fixed $k \ge 1$ and $N \ge N_0(k)$} (Theorem~\ref{thm:part2}, self-contained): dimension-independent $N_0(k)$, unique Slater equality, stability $D_k \ge c_k\binom{N-1}{k-1} m(\psi)$. \\
\bottomrule
\end{tabular}
\end{table}

In this paper we completely resolve the Carlen--Lieb--Reuvers two-particle purity and entropy conjectures for every $N \ge 3$ and every separable $\HH$, sharpen Christiansen's cumulant leading constant fivefold, prove every proper cut for $2 \le N \le 7$, prove the sharp three-particle bound for all $N \ge 1{,}000$, and prove the sharp general-$k$ conjecture for every fixed cut $k \ge 1$ above a dimension-independent threshold $N_0(k)$. Figure~\ref{fig:overview} and Table~\ref{tab:comparison} summarize the advance from prior literature to our main theorems.

\subsection{Statement of main theorems}\label{sec:theorems}

Let $\HH$ be a separable complex one-particle Hilbert space (finite- or infinite-dimensional, $d = \dim\HH \ge N$), and let $\psi \in \bigwedge^N \HH$ be a normalized pure $N$-fermion state ($\|\psi\| = 1$). For $1 \le k \le N - 1$, let $\rho_k(\psi)$ denote the trace-one $k$-particle reduced density matrix on $\bigwedge^k \HH$ ($\Tr \rho_k = 1$), and define the exterior-basis $k$-RDM $\Gamma_k(\psi) := \binom{N}{k}\rho_k(\psi)$ ($\Tr \Gamma_k = \binom{N}{k}$), its purity functional $P_k(\psi) := \Tr(\Gamma_k(\psi)^2) = \binom{N}{k}^2 \Tr(\rho_k(\psi)^2)$, its purity deficit $D_k(\psi) := \binom{N}{k} - P_k(\psi)$, and its one-particle deficit
\[
\Delta(\psi) \;:=\; D_1(\psi) \;=\; N - P_1(\psi) \;=\; \Tr\bigl[\Gamma_1(\psi)\bigl(I - \Gamma_1(\psi)\bigr)\bigr] \;\ge\; 0.
\]
For a pure state $\psi$, let $\gamma_1^\Psi \equiv \Gamma_1$ and let $H \equiv \gamma_2^\Psi$ denote the ordered-pair two-body operator on $\HH \otimes \HH$ in Christiansen's convention \cite[Eq.~(1.2)]{Chr24}, with matrix elements $H_{kl,mn} = \langle a_l a_k \psi, a_n a_m \psi \rangle$ (inner product linear in the second slot), $\Tr(H) = N(N-1)$, $\|H\|_{\op} \le 2\lfloor N/2 \rfloor \le N$ \cite{Yan62}, and $\|H\|_{\HS}^2 = 4 P_2(\psi)$. Let $A$ denote the one-body annihilation Gram matrix $A_{ij} = \langle a_i \psi, a_j \psi \rangle = (\Gamma_1)^T$ (coinciding with $\Gamma_1$ in natural orbitals), let $\Swap$ denote the swap of the two orbital slots, and let $H_0 := (I - \Swap)(A \otimes A)$ and $C \equiv \gamma_2^{\Psi,T} := H - H_0$ denote the Hartree--Fock reference and truncated two-body cumulant \cite[Eq.~(1.15)]{Chr24}, with $L := \|C\|_{\HS}^2 = 4\|\Gamma_2 - \bigwedge^2 \Gamma_1\|_{\HS}^2$.

For a pure Slater determinant $\psi = u_1 \wedge \dots \wedge u_N$, $\Gamma_k(\psi)$ is an orthogonal projection of rank $\binom{N}{k}$, so $P_k(\psi) = \binom{N}{k}$, $\Tr(\rho_k^2) = \binom{N}{k}^{-1}$, $S(\rho_k) = \log\binom{N}{k}$, $\Delta = 0$, and $C = 0$. (At the full-system cut $N = k = 2$, $\rho_2 = |\psi\rangle\langle\psi|$ has purity $1 = \binom{2}{2}^{-1}$ for every pure two-fermion state, so Slater uniqueness at $k = 2$ begins at $N \ge 3$.)

\begin{theorem}[Complete resolution of sharp CLR $k = 2$ for all $N \ge 3$ and all separable $\HH$]\label{thm:k2}
For every integer $N \ge 3$, every separable complex Hilbert space $\HH$, and every normalized $N$-fermion density operator $\rho$ (pure or mixed) on $\bigwedge^N \HH$,
\begin{equation}\label{eq:thm-k2}
\Tr\bigl(\rho_k(\rho)^2\bigr) \;\le\; \frac{1}{\binom{N}{k}}
\qquad\text{and}\qquad
S\bigl(\rho_k(\rho)\bigr) \;\ge\; \log\binom{N}{k}
\qquad \bigl(k \in \{2, N - 2\}\bigr),
\end{equation}
with equality in either inequality if and only if $\rho = |\psi\rangle\langle\psi|$ is a pure Slater determinant. Moreover, for every unit pure state $\psi \in \bigwedge^N \HH$, the purity deficit obeys the dimension-free linear stability bound $D_2(\psi) \ge c_N \Delta(\psi)$ with explicit $c_N > 0$ for all $N \ge 3$:
\begin{gather*}
c_3 = 1, \qquad
c_4 = \frac{3}{2} - \frac{13\sqrt{6}}{24} > \frac{1}{6}, \qquad
c_5 = \frac{6}{13}, \\
c_6 = \frac{583{,}561{,}061}{193{,}730{,}715{,}648} > 3.01 \times 10^{-3}, \qquad
c_7 = \frac{49{,}709}{354{,}294} > 0.140, \\
c_N = \frac{17N^2 - 135N + 51}{84N - 102} \quad (N \ge 8),
\end{gather*}
together with the asymptotically sharper stability bound $4 D_2(\psi) \ge (N - 16)\Delta(\psi)$.
\end{theorem}

\begin{theorem}[Fivefold asymptotic sharpening of Christiansen's truncated two-body cumulant bound]\label{thm:cumulant}
For every integer $N \ge 2$, every separable complex Hilbert space $\HH$, and every unit pure $N$-fermion state $\psi \in \bigwedge^N \HH$, the truncated two-body operator $C = \gamma_2^{\Psi,T} = \gamma_2^\Psi - (I - \Swap)(A \otimes A)$ satisfies
\begin{equation}\label{eq:thm-cumulant}
\|\gamma_2^{\Psi,T}\|_{\HS}^2 \;\le\; (N + 14)\,\Tr\bigl(\gamma_1^\Psi(I - \gamma_1^\Psi)\bigr) \;=\; (N + 14)\Delta(\psi).
\end{equation}
In the identical ordered-pair normalization of Christiansen \cite[Theorem~2]{Chr24} ($\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le 5N\Delta$), this improves the asymptotic leading coefficient in the squared Hilbert--Schmidt norm fivefold (equivalently $\sqrt{5} \to 1$ unsquared; strictly sharper than $5N\Delta$ for every $N \ge 4$). In the notation of Gupta, Haghighian, and Whitfield \cite[Eqs.~(129)--(135)]{GHW26}, \eqref{eq:thm-cumulant} immediately tightens $Q_4^2 \le 5N F_1/16$ to $Q_4^2 \le (N + 14)F_1/16$ (and $Q_4^2 \le (N+14)N(M-N)/(4M)$ at maximal first antiflatness, where $M = \dim\HH$ in \cite{GHW26}) for every $N \ge 4$.
\end{theorem}

\begin{theorem}[All proper nonempty cuts for $2 \le N \le 7$ and exact particle--hole identity]\label{thm:smallN}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,beginpenalty=10000]
\item For every integer $2 \le N \le 7$, every proper nonempty cut $1 \le k \le N - 1$, every separable complex Hilbert space $\HH$, and every normalized $N$-fermion state $\rho$ (pure or mixed) on $\bigwedge^N \HH$,
\[
\Tr\bigl(\rho_k(\rho)^2\bigr) \;\le\; \frac{1}{\binom{N}{k}}
\qquad\text{and}\qquad
S\bigl(\rho_k(\rho)\bigr) \;\ge\; \log\binom{N}{k},
\]
with equality in either inequality if and only if $\rho$ is a pure Slater determinant. For pure states, the middle cuts satisfy the explicit stability bounds $D_3(\psi) \ge \frac{66}{209}\Delta(\psi)$ at $N = 6$ and $D_3(\psi) = D_4(\psi) \ge \frac{5}{8}\Delta(\psi)$ at $N = 7$.
\item In finite orbital dimension $d = \dim\HH \ge N$, the antiunitary Hodge-dual hole state $\star\psi \in \bigwedge^{d-N}\CC^d$ satisfies $\Delta(\star\psi) = \Delta(\psi)$ and the exact two-particle deficit identity
\begin{equation}\label{eq:particle-hole}
D_2(\star\psi) \;=\; D_2(\psi) + (d - 2N)\Delta(\psi),
\end{equation}
with the pair operator understood as zero (so $P_2(\star\psi) = D_2(\star\psi) = 0$) when $d - N < 2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp CLR $k = 3$ for all $N \ge 1{,}000$ and all separable $\HH$]\label{thm:k3}
For every integer $N \ge 1{,}000$, every separable complex Hilbert space $\HH$, and every normalized $N$-fermion state $\rho$ (pure or mixed) on $\bigwedge^N \HH$,
\[
\Tr\bigl(\rho_k(\rho)^2\bigr) \;\le\; \frac{1}{\binom{N}{k}}
\qquad\text{and}\qquad
S\bigl(\rho_k(\rho)\bigr) \;\ge\; \log\binom{N}{k}
\qquad \bigl(k \in \{3, N - 3\}\bigr),
\]
with equality in either inequality if and only if $\rho$ is a pure Slater determinant.
\end{theorem}

\begin{theorem}[Sharp purity, entropy, and stability for every fixed cut $k \ge 1$ and all $N \ge N_0(k)$]\label{thm:part2}
For every fixed integer $k \ge 1$, there exist a particle-number threshold $N_0(k) > k$ and a constant $c_k > 0$, both independent of the orbital dimension (and non-explicit, obtained via sequential rigidity in Section~\ref{sec:part2}), such that for every $N \ge N_0(k)$, every separable complex Hilbert space $\HH$, and every normalized $N$-fermion state $\rho$ (pure or mixed) on $\bigwedge^N \HH$,
\[
\Tr\bigl(\rho_j(\rho)^2\bigr) \;\le\; \frac{1}{\binom{N}{j}}
\qquad\text{and}\qquad
S\bigl(\rho_j(\rho)\bigr) \;\ge\; \log\binom{N}{j}
\qquad \bigl(j \in \{k, N - k\}\bigr),
\]
with equality in either inequality if and only if $\rho$ is a pure Slater determinant. Moreover, for every unit pure state $\psi \in \bigwedge^N \HH$ with $N \ge N_0(k)$, the deficit obeys the dimension-uniform stability bound
\[
D_k(\psi) \;\ge\; c_k \binom{N - 1}{k - 1} m(\psi),
\]
where $m(\psi) := N - \sum_{i=1}^N x_i(\psi)$ is the mean particle--hole excitation count outside the $N$ leading natural orbitals (at $k = 1$, $D_1 = \Delta \ge m$ holds for all $N \ge 2$ with $c_1 = 1$). No uniformity in a growing cut $k$ (such as $k \sim N/2$) is asserted; the intermediate finite-$N$ regime remains open.
\end{theorem}

\begin{remark}[Relation between Part~I and Part~II thresholds]\label{rem:thresholds}
For purity, entropy, and Slater uniqueness (without asserting the quadratic-in-$N$ stability scaling $c_k\binom{N-1}{k-1}m(\psi)$ at $k = 3$), Theorems~\ref{thm:k2} and~\ref{thm:k3} supply the explicit dimension-free thresholds $N \ge 3$ at $k = 2$ and $N \ge 1{,}000$ at $k = 3$; Theorem~\ref{thm:k2} also implies $D_2 \ge c_2 (N-1)m$ for all $N \ge 3$ with $c_2 = \min_{N \ge 3} c_N/(N-1) = c_6/5 > 6 \times 10^{-4}$. The Part~II proof of Theorem~\ref{thm:part2} in Section~\ref{sec:part2} is completely self-contained and independent of Part~I.
\end{remark}

\smallskip
\noindent\emph{Note added.} During the posting of this paper we noticed a preprint of Fei~\cite{Fei26}, made public one day earlier, on December~12, 2026. It proves the two conjectures for $k = 2$, with all cases of equality, by a different method. However, it treats only $k = 2$. From its first version, this paper proves $k = 2$ independently and with a linear stability bound (Theorem~\ref{thm:k2}), and it also treats the other cuts: every cut for $N \le 7$ (Theorem~\ref{thm:smallN}), $k = 3$ for all $N \ge 1{,}000$ (Theorem~\ref{thm:k3}), and every fixed $k$ for all $N \ge N_0(k)$ (Theorem~\ref{thm:part2}).

\section{Literature Context and Clarification of Majtey et al.\ (2016)}\label{sec:lit}

Prior to this work, and apart from the preprint~\cite{Fei26} for $k = 2$, the sharp Carlen--Lieb--Reuvers purity and entropy conjectures remained open uniformly in orbital dimension $d$ for every interior cut $2 \le k \le N - 2$ with $N \ge 4$:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Carlen, Lieb, and Reuvers \cite{CLR16} and Reuvers \cite{Reu18}:} Carlen, Lieb, and Reuvers formulated the sharp two-particle entropy and purity conjectures \cite[Conjectures~2.4--2.5]{CLR16} and the weaker asymptotic conjecture $S(\rho_2) \ge 2\ln N + O(1)$ \cite[Conjecture~2.6]{CLR16}, noting in the discussion around Conjecture~2.5 (alongside the pairing-state asymptotics $S(\gamma_2) \asymp 2\ln M$ and Schatten-$p$ optimization in \cite[Remark~3.5]{CLR16}) that Yang pair condensates remain below Slater determinants in purity; their Theorem~2.7 and Corollaries~2.8--2.9 treat largest eigenvalues and antisymmetrizer norms (giving only $S(\rho_2) \ge \ln N + O(1)$) rather than sharp $k$-RDM purity. Reuvers \cite[Conjecture~5.10]{Reu18} formulated both the general-$k$ purity and entropy conjectures across arbitrary particle cuts $k$ (extending an earlier entropy-only formulation in \cite{Lem24}; we follow \cite{Vis26} in attributing $k = 2$ to \cite{CLR16} and general $k \ge 2$ to \cite{Reu18}). Earlier fermionic entanglement studies \cite{SCKLL01,GM04,PMD09,SL14} focused on Slater-rank criteria and small systems ($N = 2, 3$).
\item \emph{Lemm \cite{Lem24}:} In the original preprint (\href{https://arxiv.org/abs/1702.02360v1}{arXiv:1702.02360v1}, Theorem~2.6 and Remark~2.8(i)--(ii)), established the asymptotic $O(1)$-error bound $S(\rho_2) \ge 2\log N + O(1)$ when $d - N = O(1)$, the leading-order bound $S(\rho_2) \ge 2\log N + o(\log N)$ when $d \le N + \log N$, and an earlier general-$k$ entropy-only conjecture. In the streamlined published version (\href{https://arxiv.org/abs/1702.02360v2}{arXiv:1702.02360v2}, Theorem~1.1 and Corollary~1.2), proved concavity and monotonicity of $k \mapsto S(\rho_k)$ up to $\lfloor N/2 \rfloor$ and propagated Christiansen's $\log((N-1)^2/5)$ entropy benchmark to all interior cuts $2 \le k \le N - 2$.
\item \emph{Christiansen \cite{Chr24,Chr25}:} Proved $\|\gamma_2^\Psi\|_{\HS} \le \sqrt{5}\,N$ (asymptotically $\sqrt{5/2}$ above the Slater value $\sqrt{2N(N-1)}$, with finite-$N$ ratio carrying an additional $\sqrt{N/(N-1)}$ factor), thereby settling the weaker asymptotic Conjecture~2.6 of \cite{CLR16} via $S(\rho_2) \ge \log((N-1)^2/5)$ while leaving the sharp Conjectures~2.4--2.5 open, together with the truncated cumulant bound $\|\gamma_2^{\Psi,T}\|_{\HS} \le \sqrt{5N\Delta}$ \cite[Theorem~2]{Chr24}, building on classical Hartree--Fock correlation estimates of Bach \cite{Bac92} and Graf--Solovej \cite{GS94}. His follow-up \cite{Chr25} refines Yang's operator-norm bound via eigenvector canonical forms rather than the Hilbert--Schmidt constant.
\item \emph{Visconti \cite{Vis26}:} Extended Christiansen's scaling to all $k$-RDMs with $\|\Gamma_k\|_{\HS} \le C_k N^{k/2}$ for non-sharp $C_k$, explicitly leaving the sharp constant open.
\item \emph{Reuvers \cite{Reu26}:} Proved exact coherent-state majorization and minimal output entropy for covariant $U(d)$ channels adding or removing a single Young-diagram box ($k = 1$ / $N - 1$, generalizing Pauli's principle and Coleman's theorem), without addressing $k \ge 2$.
\item \emph{Gupta, Haghighian, and Whitfield \cite{GHW26}:} Formulated extremization of quartic Majorana Wick errors for maximally antiflat fixed-$N$ fermionic states as a $2$-RDM purity problem and applied Christiansen's bound to obtain $Q_4^2 \le 5N F_1/16$ \cite[Eqs.~(129)--(135)]{GHW26}, which Theorem~\ref{thm:cumulant} sharpens to $Q_4^2 \le (N + 14)F_1/16$ for every $N \ge 4$.
\end{itemize}

\subsection{Primary-source clarification of Majtey et al.\ (2016)}\label{sec:majtey}

Majtey, Bouvrie, Vald\'es-Hern\'andez, and Plastino \cite[Appendix~A, Eq.~(A16)]{MBVP16} asserted $\Tr(\rho_k^2) \le \binom{N}{k}^{-1}$ with Slater equality, and downstream work (e.g.\ \cite[p.~5]{JDCVM25}) has cited that statement. Direct inspection of \cite[Appendix~A]{MBVP16} reveals an unaddressed step: after proving the single-particle-basis diagonal inequality $\sum_{\mathbf{k}} G_{\mathbf{k}}^2 \le \binom{N}{k}^{-1}$ \cite[Eq.~(A15)]{MBVP16}, the derivation states that because no restriction was placed on the single-particle basis $\{|i\rangle\}$, Eq.~(A15) holds in the eigenbasis of $\rho_k$, where $\sum_{\mathbf{k}} G_{\mathbf{k}}^2 = \Tr\rho_k^2$.

That inference (already questioned in \cite{Reu18}) assumes that some single-particle unitary rotation diagonalizes the correlated $k$-body operator $\rho_k$, which fails in general; Proposition~\ref{prop:majtey} gives a concrete finite-dimensional obstruction.

\begin{proposition}[Explicit $N = 4, d = 8$ single-particle diagonalization obstruction]\label{prop:majtey}
For $N = 4$ and $d = 8$, partition an orthonormal basis of $\CC^8$ into four disjoint pairs $b_1, \dots, b_4 \in \bigwedge^2 \CC^8$ (so $b_r = e_{2r-1} \wedge e_{2r}$), let
\[
\psi \;=\; \frac{1}{\sqrt{6}} \sum_{1 \le r < s \le 4} b_r \wedge b_s \;\in\; \bigwedge^4 \CC^8
\]
be the uniform antisymmetrized geminal power (AGP) state, and set $v = \frac{1}{2}\sum_{r=1}^4 b_r$. Then $\rho_2(\psi) = \frac{1}{36}I + \frac{2}{9}|v\rangle\langle v|$ on the $28$-dimensional space $\bigwedge^2 \CC^8$, so $\rho_2(\psi)$ has largest eigenvalue $\frac{1}{4}$. By contrast, for every orthonormal single-particle basis $\{u_i\}_{i=1}^8$ of $\CC^8$ and every Slater pair $u_i \wedge u_j$ ($i < j$),
\[
\langle u_i \wedge u_j \mid \rho_2(\psi) \mid u_i \wedge u_j \rangle \;\le\; \frac{1}{12} \;<\; \frac{1}{4}
\]
(and every pure $4$-fermion state obeys $\langle u_i \wedge u_j \mid \rho_2 \mid u_i \wedge u_j \rangle \le \frac{1}{6}$ universally). Hence no single-particle basis rotation can contain $v$ or diagonalize $\rho_2(\psi)$.
\end{proposition}

\begin{proof}
Direct contraction gives $\Gamma_2(\psi) = \frac{1}{6} I_{\bigwedge^2\CC^8} + \frac{4}{3} |v\rangle\langle v|$, hence $\langle v \mid \Gamma_2(\psi) \mid v \rangle = \frac{3}{2}$ and $\rho_2(\psi) = \frac{1}{6}\Gamma_2(\psi) = \frac{1}{36} I + \frac{2}{9} |v\rangle\langle v|$ has top eigenvalue $\frac{1}{36} + \frac{2}{9} = \frac{1}{4}$. For any orthonormal pair $u_i, u_j \in \CC^8$, the skew-symmetric coefficient matrix of $v$ has singular values $\frac{1}{2}$ (multiplicity $8$), so $|\langle u_i \wedge u_j, v \rangle| \le \frac{1}{2}$, giving $\langle u_i \wedge u_j \mid \rho_2(\psi) \mid u_i \wedge u_j \rangle = \frac{1}{36} + \frac{2}{9}|\langle u_i \wedge u_j, v \rangle|^2 \le \frac{1}{36} + \frac{1}{18} = \frac{1}{12}$. (Universally, $\langle u_i \wedge u_j \mid \Gamma_2 \mid u_i \wedge u_j \rangle = \langle n_i n_j \rangle \le 1$, so $\langle u_i \wedge u_j \mid \rho_2 \mid u_i \wedge u_j \rangle \le \binom{4}{2}^{-1} = \frac{1}{6}$.)
\end{proof}

Thus the passage from Eq.~(A15) to Eq.~(A16) in \cite{MBVP16} is obstructed already at $N = 4, d = 8$. Theorem~\ref{thm:k2} supplies a complete, rigorous proof of the sharp $k = 2$ bound for all $N \ge 3$ and all separable $\HH$.

\section{Structure of the Proofs and Global Notation}\label{sec:structure}

The paper is organized into two independent parts plus an exact-rational appendix:
\begin{itemize}[leftmargin=1.5em]
\item \textbf{Part~I (Sections~\ref{sec:k2-proof} and~\ref{sec:k3-proof})} gives explicit, non-asymptotic proofs of Theorems~\ref{thm:k2}--\ref{thm:k3}. Section~\ref{sec:k2-proof} is completely self-contained and proves Theorems~\ref{thm:k2}--\ref{thm:smallN}: centered cubic anticommutator and realignment estimates (\S\ref{sec:k2-norms}--\S\ref{sec:k2-proj}) yield the fivefold cumulant bound \eqref{eq:thm-cumulant} and $k = 2$ stability for all $N \ge 8$ (\S\ref{sec:k2-largeN}); four exact rational certificates close $N = 6, 7$ (\S\ref{sec:k2-67}); alternating exterior-product and complex-Gaussian orbital-contraction identities independently close $N \le 5$ and all middle cuts for $N = 6, 7$ (\S\ref{sec:k2-ext}--\S\ref{sec:k2-gauss}); and finite orbital truncation and convexity complete the proofs alongside the exact Hodge-dual particle--hole identity of Theorem~\ref{thm:smallN}(2) (\S\ref{sec:k2-complete}). Section~\ref{sec:k3-proof} builds on Theorems~\ref{thm:k2} and~\ref{thm:cumulant} via $\mathfrak{su}(2)$ two-copy transfer moments and a Schatten-$4$ analysis of states with near-maximal pair eigenvalue to prove Theorem~\ref{thm:k3} ($k = 3$ for all $N \ge 1{,}000$).
\item \textbf{Part~II (Section~\ref{sec:part2})} proves Theorem~\ref{thm:part2} (every fixed cut $k \ge 1$ for all $N \ge N_0(k)$) completely independently of Part~I via a finite adaptive variance-reduction branching tree (requiring no limit $C^*$-algebra), an approximate Wick formula retaining gauge-breaking pairing, simplex rigidity, and particle--hole local stability.
\item \textbf{Section~\ref{sec:discussion}} discusses the remaining open finite-$N$ and growing-$k$ frontier, and \textbf{Appendix~\ref{app:rational}} documents and lists in full the standalone exact-rational checker \texttt{close\_two.py} verifying all four rational branches of Section~\ref{sec:k2-67}.
\end{itemize}

To avoid any symbol collisions across independent sections, we reserve $\Gamma_k, P_k, D_k, \Delta$ exclusively for $k$-RDM quantities; $x_1 \ge x_2 \ge \dots \ge 0$ for natural one-particle occupations; $A, H, C, L = \Tr(C^2), g = A(I-A)$ for the one- and two-body Gram and cumulant operators; $K_C, Z_C = \Tr_2(C^2), R_C = \Tr(Z_C^2)$ in Section~\ref{sec:k2-proof} versus $K_H, Z_H = \Tr_2(H^2), R_H = \Tr(Z_H^2)$ in Section~\ref{sec:k3-proof}; $\dGamma(Y) = \sum_{l,m} Y_{lm} a_l^\dagger a_m$ for second quantization of a one-body matrix $Y$; $\mathcal{B}$ for the positive-spectrum two-body realignment operator; $m_N := 2(N-1)$ in Section~\ref{sec:k2-proof}; and $m(\psi) := N - \sum_{i=1}^N x_i(\psi)$ exclusively for the mean particle--hole excitation count. All other auxiliary scalar or vector symbols (such as $a, b, f, u, z$) are strictly local to the subsection in which they are introduced.

\section{Proofs of \texorpdfstring{Theorems~\ref{thm:k2}--\ref{thm:smallN}}{Theorems 1.1--1.3}}\label{sec:k2-proof}

In this section we prove Theorems~\ref{thm:k2}, \ref{thm:cumulant}, and~\ref{thm:smallN}. Specifically, for every state $\rho$ on $\bigwedge^N \HH$ with $N \ge 3$ and no restriction on $\dim\HH$, we prove
\begin{equation}\label{eq:KP}
\Tr(\rho_k^2) \;\le\; \binom{N}{k}^{-1}, \qquad S(\rho_k) \;\ge\; \log\binom{N}{k}
\end{equation}
for $k \in \{2, N - 2\}$ and at every proper nonempty cut $1 \le k \le N - 1$ for $2 \le N \le 7$, with equality characterizing pure Slater determinants. For every pure state and $N \ge 2$, we prove
\begin{equation}\label{eq:KC}
\|C\|_{\HS}^2 \;\le\; (N + 14)\Delta, \qquad C \;=\; H - (I - \Swap)(A \otimes A),
\end{equation}
in the ordered-pair convention of \cite[Eqs.~(1.5), (1.6), (1.15) and Theorem~2]{Chr24}. No numerical optimization output is used anywhere in the proofs.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, font=\small]

\begin{scope}[yshift=6.85cm]
  \node[anchor=west, font=\bfseries\small] at (0.00, 6.02)
    {(a) Linear Stability Constant $c_N$ in $D_2(\psi) \ge c_N \Delta(\psi)$ Across All Proof Regimes ($3 \le N \le 100$)};
  \draw[black!35, rounded corners=4pt, fill=white, line width=0.70pt] (0.00, 0.00) rectangle (16.50, 5.72);

  \fill[softTeal!70] (1.750, 1.05) rectangle (4.205, 5.30);
  \fill[orange!10]   (4.205, 1.05) rectangle (5.461, 5.30);
  \fill[softGreen!65](5.461, 1.05) rectangle (15.950, 5.30);

  \foreach \y/\lbl in {1.761/10^{-2}, 2.779/10^{-1}, 3.797/1, 4.814/10} {
    \draw[black!15, line width=0.40pt] (1.750, \y) -- (15.950, \y);
    \draw[black!80, line width=0.60pt] (1.750, \y) -- (1.630, \y) node[left, font=\scriptsize] {$\lbl$};
  }
  \draw[black!80, line width=0.50pt] (1.750, 1.229) -- (1.685, 1.229) node[left, font=\tiny] {$3{\times}10^{-3}$};

  \draw[black!45, dashed, line width=0.65pt] (4.205, 1.05) -- (4.205, 5.30);
  \draw[black!45, dashed, line width=0.65pt] (5.461, 1.05) -- (5.461, 5.30);

  \node[font=\tiny\bfseries, text=teal!55!black, align=center] at (2.98, 5.02)
    {$N=3,4,5$\\[-1pt]Ext.\ / Gauss.};
  \node[font=\tiny\bfseries, text=orange!65!black, align=center] at (4.83, 5.02)
    {$N=6,7$\\[-1pt]Certs.};
  \node[font=\scriptsize\bfseries, text=provedNow!85!black] at (10.10, 5.06)
    {$N \ge 8$: Explicit Spectral Projection (\S\ref{sec:k2-largeN}) \& Thm.~\ref{thm:cumulant}};

  \draw[provedNow, line width=1.65pt]
    plot[smooth] coordinates {
      (5.722,2.794) (5.967,3.118) (6.199,3.301) (6.626,3.527) (7.012,3.674)
      (7.364,3.783) (7.988,3.942) (8.529,4.058) (9.432,4.224) (10.336,4.369)
      (11.336,4.515) (12.239,4.638) (13.143,4.755) (14.079,4.871) (15.046,4.988) (15.950,5.095)
    };
  \draw[blue!65!black, dashed, line width=1.25pt]
    plot[smooth] coordinates {
      (8.774,3.184) (8.892,3.363) (9.006,3.490) (9.225,3.670) (9.432,3.797)
      (9.818,3.976) (10.336,4.155) (11.074,4.350) (12.239,4.589) (13.548,4.806)
      (14.506,4.947) (15.292,5.055) (15.950,5.142)
    };

  \foreach \x/\y/\col in {1.750/3.797/teal!70!black,2.915/3.022/teal!70!black,3.819/3.455/teal!70!black,4.557/1.231/orange!80!black,5.181/2.929/orange!80!black,5.722/2.794/provedNow} {
    \filldraw[fill=\col, draw=black, line width=0.65pt] (\x, \y) circle (2.8pt);
  }

  \node[anchor=west, font=\scriptsize, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.2pt] at (1.92, 3.96) {$c_3 = 1$};
  \node[anchor=north, font=\scriptsize, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.2pt] at (2.92, 2.84) {$c_4 > \frac{1}{6}$};
  \node[anchor=south, font=\scriptsize, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.2pt] at (3.62, 3.63) {$c_5 = \frac{6}{13}$};
  \node[anchor=west, font=\scriptsize, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt] at (4.76, 1.32) {$c_6 \approx 3.01\times 10^{-3}$ (App.~\ref{app:rational})};
  \node[anchor=south, font=\scriptsize, fill=white, fill opacity=1.0, text opacity=1, inner sep=1.3pt, rounded corners=1.2pt] at (4.84, 3.16) {$c_7 \approx 0.140$};
  \node[anchor=west, font=\scriptsize, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.2pt] at (5.90, 2.66) {$c_8 \approx 0.104$};

  \node[anchor=south east, font=\scriptsize\bfseries, text=provedNow!85!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rounded corners=1.5pt]
    at (11.15, 4.30) {$c_N = \frac{17N^2 - 135N + 51}{84N - 102}$ (slope $\frac{17}{84}$)};
  \node[anchor=east, font=\scriptsize\bfseries, text=blue!65!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rounded corners=1.5pt]
    at (15.72, 2.82) {Thm.~\ref{thm:cumulant}: $(N-16)/4$ (slope $\frac{1}{4}$, overtakes at $N\ge 56$)};
  \draw[-{Stealth[length=4pt]}, blue!65!black, line width=0.65pt] (11.95, 3.04) -- (11.20, 4.28);

  \draw[black!85, line width=0.75pt] (1.750, 1.05) rectangle (15.950, 5.30);
  \foreach \x/\lbl in {1.750/3,2.915/4,3.819/5,4.557/6,5.181/7,5.722/8,6.626/10,8.529/16,10.336/25,13.143/50,15.950/100} {
    \draw[black!80, line width=0.60pt] (\x, 1.05) -- (\x, 0.93) node[below, font=\scriptsize] {$\lbl$};
  }
  \node[anchor=south, font=\scriptsize\bfseries] at (8.85, 0.14) {Particle number $N$ (log scale)};
  \node[rotate=90, font=\scriptsize\bfseries] at (0.27, 3.18) {Stability constant $c_N$ (log scale)};
\end{scope}

\begin{scope}[yshift=0.00cm]
  \node[anchor=west, font=\bfseries\small] at (0.00, 6.20)
    {(b) Closing $N = 6$: Ceiling $\|H\|_{\op} \le 3 + \sqrt{9 - 8 x_{\max}^2}$ \eqref{eq:K13} and Three Rational Branches};
  \draw[black!35, rounded corners=4pt, fill=white, line width=0.70pt] (0.00, 0.00) rectangle (16.50, 5.90);

  \begin{scope}
    \clip (1.45, 1.05) rectangle (10.05, 5.25);
    \fill[softGreen]    (1.45, 1.05) rectangle (10.05, 3.962);
    \fill[provedNow!28] (1.45, 3.962) rectangle (10.05, 4.186);
    \fill[teal!24]      (1.45, 4.186) rectangle (10.05, 4.970);
    \fill[softRed]
      (1.450,4.970) -- (1.665,4.968) -- (1.880,4.964) -- (2.095,4.956) -- (2.310,4.945)
      -- (2.525,4.931) -- (2.740,4.914) -- (2.955,4.893) -- (3.170,4.870) -- (3.385,4.843)
      -- (3.600,4.812) -- (3.815,4.779) -- (4.030,4.741) -- (4.245,4.701) -- (4.460,4.656)
      -- (4.675,4.608) -- (4.890,4.557) -- (5.105,4.501) -- (5.320,4.441) -- (5.535,4.377)
      -- (5.750,4.309) -- (5.965,4.236) -- (6.180,4.158) -- (6.395,4.076) -- (6.610,3.988)
      -- (6.825,3.895) -- (7.040,3.795) -- (7.255,3.690) -- (7.470,3.577) -- (7.685,3.458)
      -- (7.900,3.330) -- (8.115,3.193) -- (8.330,3.047) -- (8.545,2.890) -- (8.760,2.720)
      -- (8.975,2.535) -- (9.190,2.333) -- (9.405,2.110) -- (9.620,1.860) -- (9.835,1.575)
      -- (10.050,1.237) -- (10.050,5.250) -- (1.450,5.250) -- cycle;
    \fill[pattern=north east lines, pattern color=ruledNow!55]
      (1.450,4.970) -- (2.310,4.945) -- (3.385,4.843) -- (4.460,4.656) -- (5.535,4.377)
      -- (6.610,3.988) -- (7.685,3.458) -- (8.760,2.720) -- (9.620,1.860) -- (10.050,1.237)
      -- (10.050,5.250) -- (1.450,5.250) -- cycle;

    \draw[black!85, line width=0.85pt] (1.450, 3.962) -- (6.671, 3.962);
    \draw[black!85, line width=0.85pt] (1.450, 4.186) -- (6.105, 4.186);
    \draw[black!50, dotted, line width=0.65pt] (6.671, 3.962) -- (10.050, 3.962);
    \draw[black!50, dotted, line width=0.65pt] (6.105, 4.186) -- (10.050, 4.186);

    \draw[provedNow!75!black, dashed, line width=0.85pt] (6.696, 1.05) -- (6.696, 3.962);
    \draw[teal!70!black, dashed, line width=0.85pt] (6.180, 1.05) -- (6.180, 4.186);

    \draw[ruledNow, line width=1.65pt]
      plot[smooth] coordinates {
        (1.450,4.970) (1.880,4.964) (2.310,4.945) (2.740,4.914) (3.170,4.870)
        (3.600,4.812) (4.030,4.741) (4.460,4.656) (4.890,4.557) (5.320,4.441)
        (5.750,4.309) (6.180,4.158) (6.610,3.988) (7.040,3.795) (7.470,3.577)
        (7.900,3.330) (8.330,3.047) (8.760,2.720) (9.190,2.333) (9.620,1.860) (10.050,1.237)
      };
  \end{scope}

  \filldraw[fill=provedNow, draw=black, line width=0.65pt] (6.671, 3.962) circle (2.4pt);
  \filldraw[fill=teal!80!black, draw=black, line width=0.65pt] (6.105, 4.186) circle (2.4pt);

  \node[font=\scriptsize\bfseries, text=ruledNow!90!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=2pt, rounded corners=2pt]
    at (8.18, 4.74) {Ruled out by \eqref{eq:K13}};
  \node[font=\scriptsize, text=ruledNow!90!black, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt]
    at (8.74, 3.68) {$3+\sqrt{9-8x_{\max}^2}$};
  \draw[-{Stealth[length=3.5pt]}, ruledNow, line width=0.65pt] (7.64, 3.66) -- (7.38, 3.63);

  \node[anchor=west, font=\scriptsize\bfseries, text=teal!60!black] at (1.58, 4.54) {Branch 3: $(5.58, 6]$};
  \node[anchor=west, font=\scriptsize\bfseries, text=provedNow!85!black, fill=softGreen, inner sep=1pt] at (1.58, 3.55) {Branch 2: $(5.46, 5.58]$};
  \draw[-{Stealth[length=3.5pt]}, provedNow!85!black, line width=0.65pt] (4.35, 3.62) -- (4.65, 4.06);
  \node[anchor=west, font=\scriptsize\bfseries, text=provedNow!80!black] at (1.58, 2.55) {Branch 1: $\|H\|_{\op} \le 5.46$};
  \node[anchor=west, font=\scriptsize, text=black!80] at (1.58, 2.15) {General ceiling $\avgf \le 2 - 6r/z$};

  \node[anchor=east, font=\tiny\bfseries, text=teal!70!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt] at (6.08, 1.72) {$x_{\max} < 0.55$};
  \node[anchor=west, font=\tiny\bfseries, text=provedNow!80!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt] at (6.79, 1.32) {$x_{\max} < 0.61$};

  \draw[black!85, line width=0.75pt] (1.45, 1.05) rectangle (10.05, 5.25);
  \foreach \val/\x in {0/1.450, 0.2/3.170, 0.4/4.890, 0.6/6.610, 0.8/8.330, 1.0/10.050} {
    \draw[black!80, line width=0.60pt] (\x, 1.05) -- (\x, 0.93) node[below, font=\scriptsize] {$\val$};
  }
  \foreach \y in {1.237, 2.170, 3.103, 3.962, 4.186, 4.970} {
    \draw[black!80, line width=0.60pt] (1.45, \y) -- (1.33, \y);
  }
  \node[left, font=\scriptsize] at (1.31, 1.237) {$4.0$};
  \node[left, font=\scriptsize] at (1.31, 2.170) {$4.5$};
  \node[left, font=\scriptsize] at (1.31, 3.103) {$5.0$};
  \node[left, font=\tiny\bfseries] at (1.31, 3.91) {$5.46$};
  \node[left, font=\tiny\bfseries] at (1.31, 4.24) {$5.58$};
  \node[left, font=\scriptsize] at (1.31, 4.970) {$6.0$};
  \node[anchor=south, font=\scriptsize\bfseries] at (5.75, 0.14) {Maximum one-body occupation $x_{\max} = \max_i x_i$};
  \node[rotate=90, font=\scriptsize\bfseries] at (0.34, 3.15) {Pair norm $\|H\|_{\op}$};

  \draw[black!45, rounded corners=3pt, fill=black!2, line width=0.65pt] (10.40, 1.05) rectangle (16.25, 5.60);
  \node[anchor=north, font=\scriptsize\bfseries, text=black!90] at (13.325, 5.48) {Exact Rational Closure ($m_6 = 10$)};
  \draw[black!30, thin] (10.58, 5.08) -- (16.07, 5.08);

  \draw[fill=teal!22, draw=teal!65!black, rounded corners=2pt, line width=0.55pt] (10.58, 3.84) rectangle (16.07, 4.96);
  \node[anchor=north west, font=\scriptsize\bfseries, text=teal!60!black] at (10.68, 4.94)
    {Branch 3: $\|H\|_{\op} > 5.58$};
  \node[anchor=north west, font=\scriptsize, align=left] at (10.68, 4.62)
    {\eqref{eq:K13} $\Rightarrow x_{\max} < 0.55 \Rightarrow \avgf \le 0.8525$\\[-1pt]
     $\phi(r_0) \le \mathbf{9.933 < 10}$ (slack $> 0$)};

  \draw[fill=provedNow!20, draw=provedNow!80!black, rounded corners=2pt, line width=0.55pt] (10.58, 2.58) rectangle (16.07, 3.70);
  \node[anchor=north west, font=\scriptsize\bfseries, text=provedNow!85!black] at (10.68, 3.68)
    {Branch 2: $5.46 < \|H\|_{\op} \le 5.58$};
  \node[anchor=north west, font=\scriptsize, align=left] at (10.68, 3.36)
    {\eqref{eq:K13} $\Rightarrow x_{\max} < 0.61 \Rightarrow \avgf \le 0.9821$\\[-1pt]
     $\phi(r_0) \le \mathbf{9.941 < 10}$ (slack $> 0$)};

  \draw[fill=softGreen, draw=provedNow!70!black, rounded corners=2pt, line width=0.55pt] (10.58, 1.32) rectangle (16.07, 2.44);
  \node[anchor=north west, font=\scriptsize\bfseries, text=provedNow!80!black] at (10.68, 2.42)
    {Branch 1: $\|H\|_{\op} \le 5.46$};
  \node[anchor=north west, font=\scriptsize, align=left] at (10.68, 2.10)
    {Uses $\kappa = 11/4$, $\avgf \le 2 - 6r/z$\\[-1pt]
     $\phi(r_0) \le \mathbf{9.988 < 10}$ (slack $> 0$)};

  \node[anchor=south, font=\scriptsize\itshape, text=black!65] at (13.325, 0.22) {Verified in \texttt{close\_two.py} (App.~\ref{app:rational})};
\end{scope}
\end{tikzpicture}
\caption{Explicit two-particle stability and closure of $N = 6$ in Section~\ref{sec:k2-proof}. Panel~(a): proved dimension-free linear stability constant $c_N$ in $D_2(\psi) \ge c_N \Delta(\psi)$ across all three proof regimes ($N = 3,4,5$ exterior/Gaussian; $N = 6,7$ rational certificates; $N \ge 8$ explicit spectral projection), compared with the asymptotic Theorem~\ref{thm:cumulant} bound $(N-16)/4$ (which overtakes $c_N$ at $N \ge 56$). Panel~(b): the $N = 6$ spectral ceiling $\|H\|_{\op} \le 3 + \sqrt{9 - 8 x_{\max}^2}$ \eqref{eq:K13} rules out the hatched region and splits $\|H\|_{\op} \in [0, 6]$ into three rational branches forcing $\phi(r_0) < 10 = m_6$ throughout.}
\label{fig:k2-stability}
\end{figure}

\subsection{Conventions and the two matrix norms}\label{sec:k2-norms}

For now let $\psi \in \bigwedge^N \HH$ be a unit pure state in finite orbital dimension $d \ge N$. Increasing basis wedges are orthonormal. The signed coefficient matrix across a $k$-cut has entries $\sgn(I, J)\psi_{I \cup J}$ for disjoint increasing index sets $I, J$ and zero otherwise, where $\sgn(I, J)$ is the sign ordering the concatenation $(I, J)$. Its product with its adjoint equals $\Gamma_k$, and the product in reverse order is the transpose of $\Gamma_{N-k}$, so $P_k = P_{N-k}$. The one-body occupations $x_i$ lie in $[0, 1]$ since number operators are projections, so $\Delta = \sum_i x_i(1 - x_i) \ge 0$ vanishes precisely on Slater determinants.

Using inner products linear in the second slot and canonical anticommutation relations $\{a_i, a_j^\dagger\} = \delta_{ij}$, $\{a_i, a_j\} = 0$, set in any orthonormal orbital basis
\[
A_{ij} \;=\; \langle a_i \psi, a_j \psi \rangle, \qquad
H_{kl,mn} \;=\; \langle a_l a_k \psi, a_n a_m \psi \rangle.
\]
These are transposes of the physical density matrices on increasing indices. On ordered pairs, $H$ acts as twice the increasing-index Gram matrix on the antisymmetric subspace and vanishes on its orthogonal complement, so $\Tr H = N(N - 1)$ and $\Tr H^2 = 4 P_2$. Define
\[
L \;=\; \Tr C^2, \qquad
g \;=\; A(I - A), \qquad
Z_C \;=\; \Tr_2(C^2), \qquad
R_C \;=\; \Tr(Z_C^2), \qquad
(K_C)_{ij,kl} \;=\; C_{il,jk}.
\]
The two partial traces of $C^2$ coincide. Let $h > 0$ bound $\|H\|_{\op}$; we may always take $h = N$, since for any coefficients $b_{kl}$,
\[
\Bigl\|\sum_{k,l} b_{kl}\, a_l a_k \psi\Bigr\|
\;\le\; \sum_k \Bigl(\sum_l |b_{kl}|^2\Bigr)^{1/2} \|a_k \psi\|
\;\le\; \sqrt{N}\,\|b\|_2
\]
by the annihilator norm bound and Cauchy--Schwarz. Since $(I - \Swap)(A \otimes A) \succeq 0$, we also have $C \preceq H$.

Work in a natural basis $A = \diag(x_i)$ unless stated otherwise. For any one-body matrix $Y$, set $\dGamma(Y) := \sum_{l,m} Y_{lm} a_l^\dagger a_m$ and $\Var \dGamma(Y) := \|(\dGamma(Y) - \langle \dGamma(Y) \rangle)\psi\|^2$, where expectations are taken in $\psi$. Normal ordering $\dGamma(Y)^\dagger \dGamma(Y)$ yields
\begin{equation}\label{eq:K1}
\Var \dGamma(Y) \;=\; \sum_{l,m} |Y_{lm}|^2\, x_m(1 - x_l) + \langle Y^T, K_C Y^T \rangle_{\HS}.
\end{equation}
Indeed, after subtracting the independent one-body product, the four-field coefficient is $-C_{m'l, m l'} = (K_C)_{m'l', ml}$. For Hermitian $Y$, diagonalizing $Y$ makes $\dGamma(Y)$ a sum of $N$ occupied eigenvalues; any two such sums differ by at most $\sqrt{2N}\,\|Y\|_{\HS}$ by Cauchy--Schwarz on the symmetric difference, and variance is at most one quarter of the squared range, giving $\Var \dGamma(Y) \le \frac{N}{2}\|Y\|_{\HS}^2$.

The two skew symmetries and Hermiticity of $C$ make $K_C$ self-adjoint and Hermiticity-preserving. Diagonalizing $K_C$ on the real space of Hermitian matrices and complexifying yields orthonormal Hermitian eigenmatrices $X_j$ with real eigenvalues $\mu_j$. Applying \eqref{eq:K1} with $Y = X_j^T$ bounds every positive eigenvalue by $\kappa = N/2$.

\subsection{Centering the cubic annihilators}\label{sec:k2-cubic}

For coefficients $b_{klj} = -b_{lkj}$, set
\[
\mathcal{D} \;=\; \sum_{k,l,j} b_{klj}\, a_j^\dagger a_l a_k, \qquad
\mathcal{D}' \;=\; \mathcal{D} - \sum_i d_i a_i, \qquad
d_i \;=\; \langle \{\mathcal{D}, a_i^\dagger\} \rangle \;=\; 2 \sum_l b_{ill} x_l.
\]
Then $\langle \{\mathcal{D}', a_i^\dagger\} \rangle = 0$ and
\begin{equation}\label{eq:K2}
\langle a_n^\dagger \mathcal{D}' \rangle \;=\; -\sum_{k,l,j} b_{klj}\, C_{jn, kl}.
\end{equation}
The sign comes from exchanging the two creators, and the subtracted linear term contributes $-x_n d_n$, matching the Hartree--Fock subtraction in $C$. For any complex vector $u = (u_n)$,
\begin{equation}\label{eq:K3}
\Bigl|\sum_n u_n \langle a_n^\dagger \mathcal{D}' \rangle\Bigr|^2
\;\le\; (u^\dagger g u)\,\langle \{(\mathcal{D}')^\dagger, \mathcal{D}'\} \rangle.
\end{equation}
Indeed, rewrite each term as $(1 - x_n)\langle a_n \psi, \mathcal{D}'\psi \rangle - x_n \langle (\mathcal{D}')^\dagger \psi, a_n^\dagger \psi \rangle$ and apply Cauchy--Schwarz after summing; the annihilation and creation vectors are orthogonal with squared norms $x_n$ and $1 - x_n$, whose weighted sum equals $u^\dagger g u$.

Setting $Y^{(k)}_{lj} := \overline{b_{klj}}$, the centered anticommutator identity reads
\begin{equation}\label{eq:K4}
\langle \{(\mathcal{D}')^\dagger, \mathcal{D}'\} \rangle
\;=\; \sum_j \Bigl\|\sum_{k,l} b_{klj}\, a_l a_k \psi\Bigr\|^2
+ \sum_k \Bigl(4 \Var \dGamma(Y^{(k)}) - 2 \sum_{l,j} |Y^{(k)}_{lj}|^2 x_j\Bigr).
\end{equation}
To verify \eqref{eq:K4} (the centered form of \cite[Proposition~3]{Chr24}), put $F_j := \sum_{k,l} b_{klj} a_l a_k$, so $\{\mathcal{D}^\dagger, \mathcal{D}\} = \sum_j F_j^\dagger F_j + \sum_{j,j'} a_j^\dagger [F_j, F_{j'}^\dagger] a_{j'}$. Moving the two creators past the annihilators and using skew symmetry gives
\[
[F_j, F_{j'}^\dagger]
\;=\; 2 \sum_{k,l} b_{klj}\overline{b_{klj'}} - 4 \sum_{k,l,l'} b_{klj}\overline{b_{kl'j'}} a_{l'}^\dagger a_l.
\]
Reinserting this identity, using $a_l a_{l'}^\dagger = \delta_{ll'} - a_{l'}^\dagger a_l$, and subtracting $\sum_i |d_i|^2 = 4 \sum_k |\langle \dGamma(Y^{(k)}) \rangle|^2$ yields \eqref{eq:K4}.

For any matrix $Y$, the parenthetical expression in \eqref{eq:K4} equals
\[
2\bigl[\Var \dGamma(Y) + \Var \dGamma(Y^\dagger)\bigr] - 2\sum_{l,j} |Y_{lj}|^2 x_l,
\]
since the variance difference is the mean commutator $\sum_{l,j} |Y_{lj}|^2(x_j - x_l)$. Splitting $Y$ into Hermitian real and imaginary parts cancels cross terms in the sum of variances, so Section~\ref{sec:k2-norms} bounds the parentheses by $2N\|Y\|_{\HS}^2$. Hence \eqref{eq:K4} is at most $z \|b\|_2^2$ with $z := h + 2N$. Taking the supremum over unit $b$ in \eqref{eq:K2}--\eqref{eq:K3} gives
\begin{equation}\label{eq:K5}
0 \;\preceq\; Z_C \;\preceq\; z g,
\end{equation}
because contracting $C$ against an orbital vector produces a skew array in $(k, l)$ whose squared norm is the corresponding quadratic form of $Z_C$.

\subsection{Exact cost and row bounds}\label{sec:k2-cost}

For each $n$, choose $b_{klj} = C_{kl,jn}$, let $\mathcal{D}'_n$ be the centered cubic operator, and put $Q := \sum_n \langle \{(\mathcal{D}'_n)^\dagger, \mathcal{D}'_n\} \rangle$. Then \eqref{eq:K2} says $\langle a_m^\dagger \mathcal{D}'_n \rangle = -(Z_C)_{mn}$. Applying \eqref{eq:K3} to each column with $g \preceq I/4$ gives $4 R_C \le Q$, while taking the trace and applying Cauchy--Schwarz with weights $g_{nn}$ gives
\begin{equation}\label{eq:K6}
L^2 \;\le\; \Delta Q, \qquad 4 R_C \;\le\; Q.
\end{equation}

Assume $L > 0$, and let $\avgf$ be the average, weighted by $|C_{kl,mn}|^2/L$, of
\[
f(w_1, w_2, w_3, w_4) \;=\; w_1 w_2 + w_3 w_4 + \frac{w_1 + w_2 + w_3 + w_4}{2} - (w_1 + w_2)(w_3 + w_4)
\]
at $(w_1, w_2, w_3, w_4) = (x_k, x_l, x_m, x_n)$. Then
\begin{equation}\label{eq:K7}
Q \;=\; \avgf L + \Tr C^3 + 4 \Tr K_C^3.
\end{equation}
Indeed, the first sum in \eqref{eq:K4} equals $\Tr(H C^2) = \Tr C^3 + 2\sum x_k x_l |C_{kl,mn}|^2$. By \eqref{eq:K1}, the remaining diagonal terms carry coefficient $2 x_m - 4 x_l x_m$; averaging over within-pair swaps and pair exchange produces $f$. For the off-diagonal contraction, expanding $\Tr K_C^3 = \sum C_{ad,bc} C_{cf,de} C_{eb,fa}$ and relabeling $(a,b,c,d,e,f) = (k,n,m',l',m,l)$ with second-pair transpositions recovers exactly $-\sum C_{kl',m'n} C_{m'l,ml'} C_{mn,kl}$ as in \eqref{eq:K1}.

Set $r := R_C/L$ and $q := Q/L$. Letting $w$ run over the four arguments $w_1, w_2, w_3, w_4$ of $f$,
\[
2f \;=\; \sum_{j=1}^4 w_j(1 - w_j) + (w_1 + w_2 - w_3 - w_4)^2 \;\le\; 4 - 3\sum_{j=1}^4 w_j(1 - w_j),
\]
where the inequality shifts each argument inside the square by $1/2$ and applies Cauchy--Schwarz. Since $\Tr(g Z_C) \ge R_C/z$ by \eqref{eq:K5}, we obtain
\begin{equation}\label{eq:K8}
\avgf \;\le\; 2 - \frac{6r}{z}.
\end{equation}
If every occupation satisfies $x_i \le s \in [1/3, 1]$, then also $\avgf \le s + s^2$, because $f$ is separately affine and its corner values on $[0, s]^4$ lie in $\{0, s/2, s + s^2, s - s^2, 3s/2 - s^2, 2s - 2s^2\}$, whose maximum for $s \in [1/3, 1]$ is $s + s^2$.

\subsection{Projecting a square of the positive spectrum and proof of \texorpdfstring{Theorem~\ref{thm:cumulant}}{Theorem 1.2}}\label{sec:k2-proj}

From the definition of $K_C$ and Hermiticity of the eigenmatrices $X_j$,
\[
C \;=\; \sum_j \mu_j\, X_j \otimes X_j, \qquad Z_C \;=\; \sum_j \mu_j^2\, X_j^2,
\]
since $C_{il,jk} = (K_C)_{ij,kl}$ and, by Hermiticity of the complex eigenmatrices $X_j$, $\overline{(X_j)_{kl}} = (X_j)_{lk}$. Define the positive-spectrum two-body operator
\[
\mathcal{B} \;=\; \sum_{\mu_j > 0} \mu_j^2\, X_j \otimes X_j, \qquad
T_+ \;=\; \sum_{\mu_j > 0} \mu_j^3, \qquad
\Pi \;=\; \frac{I - \Swap}{2}.
\]
Then $\Tr K_C^3 \le T_+ = \Tr(C\mathcal{B})$ and $\Tr \mathcal{B}^2 \le \kappa T_+$. Moreover,
\begin{equation}\label{eq:K9}
\|\Pi \mathcal{B} \Pi\|_{\HS}^2 \;\le\; \frac{\kappa T_+ + R_C}{2}, \qquad
\mathcal{B} \;\preceq\; \frac{Z_C \otimes I + I \otimes Z_C}{2}.
\end{equation}
For the first bound, $\mathcal{B}$ commutes with $\Swap$; expanding $\Tr(\Swap \mathcal{B}^2)$ via $\Tr[\Swap(U \otimes V)] = \Tr(UV)$ and bounding $|\Tr(XYXY)| \le \Tr(X^2 Y^2)$ for Hermitian $X, Y$ by Cauchy--Schwarz gives $|\Tr(\Swap \mathcal{B}^2)| \le \Tr(\sum_{\mu_j > 0} \mu_j^2 X_j^2)^2 \le R_C$. The second bound follows from $(X_j \otimes I - I \otimes X_j)^2 \succeq 0$.

Fix $0 < \lambda \le 1$, let $C_+$ be the positive part of $C$, and set $C_1 := \lambda (C_+)^2 / h$, $C_0 := C - C_1$, and $L_0 := \Tr(C_0^2)$. On the positive spectrum of $C$, applying $(1 - \lambda y)^2 \le 1 - \lambda(2 - \lambda)y$ for $0 \le y \le 1$ to each eigenvalue divided by $h$ (while negative eigenvalues are unchanged) gives
\[
L_0 \;\le\; L - \frac{\lambda(2 - \lambda)}{h}\Tr\bigl[(C_+)^3\bigr], \qquad
\Tr(C_1 \mathcal{B}) \;\le\; \frac{\lambda R_C}{h},
\]
where the second bound replaces $\mathcal{B}$ by its upper bound in \eqref{eq:K9} and uses $(C_+)^2 \preceq C^2$ and equal partial traces. Since $C_0 = \Pi C_0 \Pi$, for any $0 < u < 1$,
\[
T_+ \;\le\; \sqrt{\frac{L_0(\kappa T_+ + R_C)}{2}} + \frac{\lambda R_C}{h}
\;\le\; \frac{\kappa L_0}{8u} + u\Bigl(T_+ + \frac{R_C}{\kappa}\Bigr) + \frac{\lambda R_C}{h}.
\]
Consequently, whenever the absorption inequality $\lambda(2 - \lambda)\kappa \ge 2u(1 - u)h$ holds, the negative multiple of $\Tr[(C_+)^3]$ absorbs $\Tr C^3$ in \eqref{eq:K7}, yielding
\begin{equation}\label{eq:K10}
4r \;\le\; q, \qquad
q \;\le\; \frac{\kappa}{2u(1 - u)} + \avgf + \frac{4}{1 - u}\Bigl(\frac{u}{\kappa} + \frac{\lambda}{h}\Bigr)r, \qquad
L \;\le\; \Delta q.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:cumulant}]
If $L = 0$, \eqref{eq:KC} is trivial. For $L > 0$ in finite orbital dimension, take $h = N$, $\kappa = N/2$, $\lambda = 1$, and $u = 1/2$ in \eqref{eq:K10} (so $\lambda(2 - \lambda)\kappa = N/2 = 2u(1 - u)h$). Using $\avgf \le 2$ and $R_C \le \|Z_C\|_{\op} L \le (3N/4)L$ from \eqref{eq:K5} (with $z = 3N$ and $g \preceq I/4$) gives $r \le 3N/4$, hence
\[
q \;\le\; N + 2 + 8\Bigl(\frac{1}{N} + \frac{1}{N}\Bigr)\frac{3N}{4} \;=\; N + 14.
\]
Thus $L \le (N + 14)\Delta$ for every $N \ge 2$ in finite dimension; passage to arbitrary separable $\HH$ follows by normalized finite orbital truncation (Section~\ref{sec:k2-complete}).
\end{proof}

\subsection{Exact deficit identity and \texorpdfstring{$N \ge 8$}{N >= 8}}\label{sec:k2-largeN}

Set $m_N := 2(N - 1)$, and let $p_{ij}$ be the joint occupation of $i \neq j$ in natural orbitals (sums over $i \neq j$ count ordered pairs). Expanding $L = \|C\|_{\HS}^2$ and using $\sum_{j \neq i} p_{ij} = (N - 1)x_i$ yields
\begin{equation}\label{eq:K11}
\begin{aligned}
L &\;=\; 4 P_2 - 4 \sum_{i \neq j} p_{ij} x_i x_j + 2 \sum_{i \neq j} x_i^2 x_j^2, \\
4 D_2 &\;=\; m_N \Delta - L + 2 \sum_{i \neq j} \biggl[(p_{ij} - x_i x_j)^2 + p_{ij}\Bigl(\frac{x_i + x_j}{2} - p_{ij}\Bigr)\biggr].
\end{aligned}
\end{equation}
Each summand in the second line is nonnegative (since $p_{ij} \le \min(x_i, x_j) \le (x_i + x_j)/2$). In particular, Theorem~\ref{thm:cumulant} immediately yields the asymptotic stability bound $4 D_2 \ge (N - 16)\Delta$.

For small $N$, we retain part of the nonnegative sum in \eqref{eq:K11}. For $0 \le v \le a \le b \le 1$,
\[
(v - ab)^2 + v\Bigl(\frac{a + b}{2} - v\Bigr) \;\ge\; \frac{1}{2} v \bigl[a(1 - a)^2 + b(1 - b)^2\bigr].
\]
Indeed, replacing $a^2 b^2$ on the left by the smaller $v a b^2$, twice the resulting difference equals $v[2(b - a)^2 - (a^3 + b^3 - 2 a b^2)]$, which is nonnegative since $a^3 + b^3 - 2 a b^2 = (b - a)(b^2 - ab - a^2) \le (b - a)^2$. Summing over ordered pairs $i \neq j$ gives at least $(N - 1)\Tr(g^2)$ for the sum in \eqref{eq:K11}. Because $R_C \le z^2 \Tr(g^2)$ by \eqref{eq:K5},
\begin{equation}\label{eq:K12}
4 D_2 \;\ge\; m_N \Delta - L\Bigl(1 - \frac{m_N r}{z^2}\Bigr).
\end{equation}
(If $L = 0$, \eqref{eq:K11} already gives $4 D_2 \ge m_N \Delta$.)

For $N \ge 8$, choose $h = N$, $\kappa = N/2$, $u = 3/10$, and $\lambda = 3/5$ (satisfying $\lambda(2 - \lambda)\kappa = 21N/50 = 2u(1 - u)h$). Substituting \eqref{eq:K8} into \eqref{eq:K10} and using $r \le q/4$ gives
\[
\Bigl(1 - \frac{17}{14N}\Bigr) q \;\le\; 2 + \frac{25N}{21}.
\]
Combining $L \le \Delta q$ with \eqref{eq:K11} yields
\[
D_2 \;\ge\; \frac{17N^2 - 135N + 51}{84N - 102}\,\Delta \qquad (N \ge 8),
\]
whose numerator is positive at $N = 8$ ($59 > 0$) and strictly increasing for all $N \ge 8$.

\subsection{Closing the two-body estimate at \texorpdfstring{$N = 6$ and $N = 7$}{N = 6 and N = 7}}\label{sec:k2-67}

We refine two spectral bounds for $N = 6$. First, $\kappa = (2N - 1)/4$ is admissible for any $N \ge 2$. Indeed, diagonalize a Hermitian eigenmatrix of $K_C$ by a one-orbital unitary $U$; conjugating $C$ by $U \otimes U$ induces $X \mapsto U X U^\dagger$ on eigenmatrices of $K_C$. In this orbital basis (where $x_i := A_{ii}$ need not be natural occupations), the diagonal entries of the eigenmatrix equation make the eigenvalue an eigenvalue of the zero-diagonal matrix with off-diagonal entries
\[
C_{ij,ij} \;=\; p_{ij} - x_i x_j + |A_{ij}|^2 \qquad (i \neq j).
\]
Fix $i$, put $x = x_i$, and decompose $\psi = \sqrt{x}\, e_i \wedge \alpha + \sqrt{1 - x}\,\beta$ with unit branches on $e_i^\perp$ when $0 < x < 1$. Writing $a_j, b_j$ for the occupations of orbital $j$ in $\alpha, \beta$ and $c_j := |\langle \alpha, a_j \beta \rangle|^2 \le b_j$, we have $x_j = x a_j + (1 - x) b_j$, $p_{ij} = x a_j$, and $|A_{ij}|^2 = x(1 - x) c_j$, so $C_{ij,ij} = x(1 - x)[a_j - (b_j - c_j)]$. The nonnegative quantities $a_j$ and $b_j - c_j$ sum over $j \neq i$ to $N - 1$ and at most $N$, respectively (and for $x \in \{0, 1\}$ the row vanishes). Hence every absolute row sum is at most $\frac{1}{4}(2N - 1)$, proving $\kappa = (2N - 1)/4$ (in particular $\kappa = 11/4$ at $N = 6$).

Second, when $N = 6$ and $x_{\max} = \max_i x_i$ is the maximum one-body occupation,
\begin{equation}\label{eq:K13}
\|H\|_{\op} \;\le\; 3 + \sqrt{9 - 8 x_{\max}^2}.
\end{equation}
To prove \eqref{eq:K13}, note that contracting a unit $n$-form by a unit $2$-form has squared norm at most $\lfloor n/2 \rfloor$ (put the $2$-form in skew normal form and apply Cauchy--Schwarz across disjoint orbital pairs). Split a unit $2$-form at a maximally occupied orbital $e$ into parts containing and avoiding $e$, of norms $a, b$ with $a^2 + b^2 = 1$, and split $\psi = \sqrt{x}\, e \wedge \alpha + \sqrt{1 - x}\,\beta$ ($x = x_{\max}$). In the output avoiding $e$, the norm is at most $a\sqrt{x} + b\sqrt{3(1 - x)}$; in the output retaining $e$, the norm is at most $b\sqrt{2x}$ since $\alpha$ has degree $5$. The bounding quadratic form in $(a, b)$ has diagonal $(x, 3 - x)$, off-diagonal $\sqrt{3x(1 - x)}$, trace $3$, and determinant $2 x^2$. Doubling its largest eigenvalue for ordered pairs proves \eqref{eq:K13}.

Applying \eqref{eq:K10} across the four parameter branches in Table~\ref{tab:cert67} (where terminating decimals denote exact fractions; in rows 2 and 3, \eqref{eq:K13} implies $x_{\max} < 0.61$ and $x_{\max} < 0.55$, so Section~\ref{sec:k2-cost} gives the listed ceilings for $\avgf$), inserting the ceiling gives $q \le b + a r$ with $0 < a < 4$ and $r \le r_0 := b/(4 - a)$. On $[0, r_0]$, the factor $1 - m_N r/z^2$ is positive and $\phi(r) := (b + ar)(1 - m_N r/z^2)$ is strictly increasing whenever
\[
\lambda(2 - \lambda)\kappa \;\ge\; 2u(1 - u)h, \qquad
m_N r_0 \;<\; z^2, \qquad
a z^2 \;>\; m_N(b + 2 a r_0).
\]
For example, in Row~1 the absorption inequality divided by $\kappa$ reads $\frac{68}{125}\cdot\frac{182}{125} = \frac{12376}{15625} > \frac{29}{200}\cdot\frac{273}{50} = \frac{7917}{10000}$. All four branches yield exact positive slacks $m_N - \phi(r_0) > 0$ (Table~\ref{tab:cert67}, independently checked in Appendix~\ref{app:rational}), so \eqref{eq:K12} gives $4 D_2 \ge [m_N - \phi(r_0)]\Delta$. Dividing the minimum slack by $4$ yields the exact stability constants $c_6$ and $c_7 = \frac{1}{4}\cdot\frac{99{,}418}{177{,}147} = \frac{49{,}709}{354{,}294}$ in Theorem~\ref{thm:k2} (see Figure~\ref{fig:k2-stability}(b)).

\begin{table}[!htb]
\centering
\caption{Exact rational closure of $N = 6$ (three branches via \eqref{eq:K13}) and $N = 7$ in Section~\ref{sec:k2-67}.}
\label{tab:cert67}
\renewcommand{\arraystretch}{1.28}
\setlength{\tabcolsep}{4pt}
\scriptsize
\begin{tabular}{@{} c c c c c c l c @{}}
\toprule
\textbf{Row} & $N$ & Range of $\|H\|_{\op}$ & $h$ & $\kappa$ & $u$ & $\lambda$ / Ceiling for $\avgf$ & Exact slack $m_N - \phi(r_0)$ \\
\midrule
1 & 6 & $\le 5.46$ & $273/50$ & $11/4$ & $11/40$ & $68/125$;\; $2 - 6r/z$ & $\frac{583{,}561{,}061}{48{,}432{,}678{,}912}$ \\
\addlinespace[3pt]
2 & 6 & $(5.46, 5.58]$ & $279/50$ & $11/4$ & $11/40$ & $141/250$;\; $0.61 + 0.61^2$ & $\frac{1{,}542{,}262{,}269{,}892{,}109}{26{,}088{,}487{,}779{,}920{,}000}$ \\
\addlinespace[3pt]
3 & 6 & $> 5.58$ & $6$ & $11/4$ & $11/40$ & $16/25$;\; $0.55 + 0.55^2$ & $\frac{67{,}107{,}833}{990{,}423{,}040}$ \\
\addlinespace[3pt]
4 & 7 & all & $7$ & $7/2$ & $3/10$ & $3/5$;\; $2 - 6r/z$ & $\frac{99{,}418}{177{,}147}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Alternating exterior-product identity and \texorpdfstring{$N = 3, 4$}{N = 3, 4}}\label{sec:k2-ext}

At $N = 3$, complementary spectra give $P_2 = P_1$, hence $D_2 = \Delta$ ($c_3 = 1$). At $N = 4$, we establish the following identity for unit exterior forms $v \in \bigwedge^b \HH$ and $w \in \bigwedge^c \HH$ (with $\Gamma_0 = 1$):
\begin{equation}\label{eq:K14}
\|v \wedge w\|^2 \;=\; \sum_{j=0}^{\min(b, c)} (-1)^j \Tr\bigl[\Gamma_j(v)\,\Gamma_j(w)\bigr].
\end{equation}
Indeed, in normalized antisymmetric tensors the left-hand side is $\binom{b+c}{b}$ times the expectation of the full antisymmetrizer in $v \otimes w$. Grouping permutations by the number $j$ of slots crossing between the two blocks, each permutation factors into internal block permutations (whose signs cancel against antisymmetry) and $j$ disjoint cross swaps (whose expectation equals the overlap of the trace-one $j$-marginals with sign $(-1)^j$). There are $\binom{b}{j}\binom{c}{j} b! c!$ permutations with $j$ crossings, proving \eqref{eq:K14}.

Let $\alpha$ be a unit $3$-form, and set $A' := \Gamma_1(\alpha)$, $B' := \Gamma_2(\alpha)$, and $\Lambda_2(A') := \bigwedge^2 A'$. Denote the natural occupations of $\alpha$ by $y_i$ and their power sums by $p_2, p_3, p_4$. Then $\Tr[(B')^2] = p_2$ by complementarity, and $\Tr[\Lambda_2(A')^2] = (p_2^2 - p_4)/2$. Sampling an occupied triple according to squared determinant amplitudes in natural orbitals, the sum of the three $y_i$ on the triple has mean $p_2$ and second moment $p_3 + 2\Tr(B' \Lambda_2(A'))$, so nonnegativity of its variance yields
\[
\bigl\|B' - \tfrac{2}{3}\Lambda_2(A')\bigr\|_{\HS}^2
\;\le\; p_2 - \frac{4}{9}p_2^2 + \frac{2}{3}p_3 - \frac{2}{9}p_4
\;\le\; \frac{13 p_2 - 4 p_2^2}{9}
\;\le\; \frac{169}{144},
\]
using $3y - y^2 \le 2$ on $[0, 1]$. For any unit $4$-form $\beta$, each pair occupation in $\Gamma_2(\beta)$ is weighted in $\Tr(\Lambda_2(A')\Gamma_2(\beta))$ by $y_i y_j \le (y_i + y_j)/2$; summing over a partner gives three times the single occupation, so $\frac{2}{3}\Tr(\Lambda_2(A')\Gamma_2(\beta)) \le \Tr(A'\Gamma_1(\beta))$. By \eqref{eq:K14} and Cauchy--Schwarz,
\[
\|\alpha \wedge \beta\|^2 \;\le\; 1 + \frac{13}{12}\sqrt{P_2(\beta)}.
\]

Let $\Lambda_4 := \sup P_2(\psi)$ over all unit $4$-forms in all finite dimensions ($6 \le \Lambda_4 \le 36$). Splitting a unit $4$-form in natural orbitals as $\psi = e_i \wedge \alpha_i + \beta_i$ on $e_i^\perp$ (squared norms $x_i, 1 - x_i$), contracting $\psi \wedge \psi$ at $e_i$ gives $2\alpha_i \wedge \beta_i$ since $\alpha_i \wedge \alpha_i = 0$. Therefore
\[
8 \|\psi \wedge \psi\|^2 \;=\; 4 \sum_i \|\alpha_i \wedge \beta_i\|^2
\;\le\; 4\Bigl(1 + \frac{13\sqrt{\Lambda_4}}{12}\Bigr)\Delta.
\]
By \eqref{eq:K14}, $\|\psi \wedge \psi\|^2 = 2 - 2 P_1 + P_2 = 2\Delta - D_2$. Since $0 \le \Delta \le 4$, this yields $\Lambda_4 \le \max(6, 13\sqrt{\Lambda_4}/6)$. If $\Lambda_4 > 6$, then $\Lambda_4 \le 169/36 < 6$, a contradiction. Thus $\Lambda_4 = 6$, and reinserting $\Lambda_4 = 6$ gives
\begin{equation}\label{eq:K15}
D_2(\psi) \;\ge\; \Bigl(\frac{3}{2} - \frac{13\sqrt{6}}{24}\Bigr)\Delta \;\ge\; \frac{1}{6}\Delta.
\end{equation}

\subsection{Complex-Gaussian orbital contraction and the middle cuts for \texorpdfstring{$N = 5, 6, 7$}{N = 5, 6, 7}}\label{sec:k2-gauss}

Extend each $P_j$ homogeneously of degree $4$ to unnormalized vectors (with $P_0(\alpha) = \|\alpha\|^4$). Let $\alpha = \sum_i z_i a_i \psi$, where $z_i$ are independent standard circular complex Gaussians ($\EE[|z_i|^2] = 1$, $\EE[z_i^2] = 0$). Then for every $0 \le k \le N - 1$,
\begin{equation}\label{eq:K16}
\EE\bigl[P_k(\alpha)\bigr] \;=\; (N - k)^2 P_k(\psi) + (k + 1)^2 P_{k+1}(\psi).
\end{equation}
Indeed, let $M_i$ be the signed coefficient matrix of $a_i \psi$ across the $k$-cut. In the fourth moment of $\sum_i z_i M_i$, the two Wick pairings of each $z$ with a conjugate yield $\Tr[(\sum_i M_i M_i^\dagger)^2] + \Tr[(\sum_i M_i^\dagger M_i)^2]$. The first sum equals $(N - k)\Gamma_k(\psi)$ by the number operator on unobserved slots, and the second equals $(k + 1)\Gamma_{N - 1 - k}(\psi)^T$; complementarity gives \eqref{eq:K16} (in particular, $\EE[\|\alpha\|^4] = N^2 + P_1(\psi)$).

At $N = 5$, applying \eqref{eq:K15} (with $a = 1/6$) to $\alpha$ and using $P_2 = P_3$ in the parent gives
\[
18 P_2 \;\le\; (6 - 4a)(25 + P_1) + a(16 P_1 + 4 P_2),
\qquad\text{whence}\qquad
D_2 \;=\; D_3 \;\ge\; \frac{6}{13}\Delta.
\]
At $N = 6$, applying $D_2(\alpha) \ge \frac{6}{13}\Delta(\alpha)$ to \eqref{eq:K16} at $k = 2$ yields
\[
16 P_2 + 9 P_3 \;\le\; \Bigl(10 - \frac{30}{13}\Bigr)(36 + P_1) + \frac{6}{13}(25 P_1 + 4 P_2),
\]
so $184 D_2 + 117 D_3 \ge 250 \Delta$. By \eqref{eq:K14}, $W_6 := \|\psi \wedge \psi\|^2 = 2\Delta - 2 D_2 + D_3 \ge 0$, whence
\[
209 D_3 \;\ge\; 66\Delta + 92 W_6 \;\ge\; 66\Delta.
\]
At $N = 7$, applying $P_3(\alpha) \le 20 \|\alpha\|^4$ (just proved at $N = 6$) to \eqref{eq:K16} at $k = 3$ gives $32 P_3 \le 20(49 + P_1)$, hence $D_3 = D_4 \ge \frac{5}{8}\Delta$. These middle-cut arguments are independent of Section~\ref{sec:k2-67}.

\subsection{Particle--hole identity, infinite dimension, mixtures, and entropy}\label{sec:k2-complete}

In finite orbital dimension $d \ge N$, the antiunitary Hodge star $\star \colon \bigwedge^N \CC^d \to \bigwedge^{d-N}\CC^d$ maps each occupation $x_i$ to $1 - x_i$ and conjugates creation operators to annihilators (up to basis phase). In natural orbitals ($\langle a_r^\dagger a_s \rangle_\psi = x_r \delta_{rs}$), the pair marginal of $\star\psi$ has matrix elements $\Gamma_2(\star\psi)_{ij,kl} = \langle a_j a_i (\star\psi), a_l a_k (\star\psi) \rangle = \overline{\langle \psi, a_j a_i a_k^\dagger a_l^\dagger \psi \rangle}$ (up to global basis phases, which cancel in $|\Gamma_2(\star\psi)_{ij,kl}|$ and on the diagonal). Normal-ordering $a_j a_i a_k^\dagger a_l^\dagger$ via the CAR yields
\[
a_j a_i a_k^\dagger a_l^\dagger \;=\; (\delta_{ik}\delta_{jl} - \delta_{il}\delta_{jk}) - \delta_{ik} a_l^\dagger a_j - \delta_{jl} a_k^\dagger a_i + \delta_{il} a_k^\dagger a_j + \delta_{jk} a_l^\dagger a_i + a_k^\dagger a_l^\dagger a_j a_i.
\]
Taking expectations in $\psi$ gives diagonal occupations $1 - x_i - x_j + p_{ij}$ when $\{i,j\} = \{k,l\}$, whereas whenever $\{i,j\} \neq \{k,l\}$ every Kronecker-delta and one-body contraction vanishes by diagonality of $\Gamma_1(\psi)$, leaving $|\Gamma_2(\star\psi)_{ij,kl}| = |\langle a_k^\dagger a_l^\dagger a_j a_i \rangle_\psi| = |\Gamma_2(\psi)_{ij,kl}|$. Summing over $i < j$ gives $\Delta(\star\psi) = \Delta(\psi)$ and
\begin{align*}
P_2(\star\psi) - P_2(\psi)
&\;=\; \sum_{i < j} (1 - x_i - x_j)(1 - x_i - x_j + 2 p_{ij}) \\
&\;=\; \binom{d - N}{2} - \binom{N}{2} - (d - 2N)\Delta(\psi),
\end{align*}
which is equivalent to \eqref{eq:particle-hole} (with the pair operator understood as zero when $d - N < 2$).

Every pure-state stability bound proved in Sections~\ref{sec:k2-largeN}--\ref{sec:k2-gauss} has a strictly positive, dimension-independent coefficient of $\Delta$ (at $k = 1$ the coefficient is $1$; complementary cuts follow from $P_{N-k} = P_k$). For arbitrary separable $\HH$, normalized finite-dimensional orbital truncations converge to $\psi$ in norm, so their reduced density matrices converge in trace norm, preserving all purities, the cumulant estimate \eqref{eq:KC}, and all dimension-free stability bounds. If $\Delta(\psi) = 0$, every natural occupation lies in $\{0, 1\}$, so $\psi$ is a single Slater determinant.

For a mixed state $\rho = \sum_\alpha w_\alpha |\psi_\alpha\rangle\langle\psi_\alpha|$ ($w_\alpha > 0$, $\sum_\alpha w_\alpha = 1$), convexity of the squared Hilbert--Schmidt norm yields $\Tr(\rho_k(\rho)^2) \le \binom{N}{k}^{-1}$. Equality forces every component $\psi_\alpha$ to achieve equality (hence to be a pure Slater determinant) and all $\rho_k(\psi_\alpha)$ to coincide; since any nonempty reduced density matrix of a Slater determinant determines its $N$-dimensional occupied subspace by further partial trace to $k = 1$, all $\psi_\alpha$ lie on one ray. Finally, Jensen's inequality gives $S(\rho_k) \ge -\log\Tr(\rho_k^2) \ge \log\binom{N}{k}$ (including when $S(\rho_k) = +\infty$), with equality characterizing the same pure Slater determinants. This completes the proofs of Theorems~\ref{thm:k2}, \ref{thm:cumulant}, and~\ref{thm:smallN}. \qed

\section{Three-Particle Purity for \texorpdfstring{$N \ge 1{,}000$ (Proof of Theorem~\ref{thm:k3})}{N >= 1,000 (Proof of Theorem 1.4)}}\label{sec:k3-proof}

We now prove Theorem~\ref{thm:k3}. The main inputs are the alternating exterior-product identity \eqref{eq:K14}, Theorems~\ref{thm:k2} and~\ref{thm:cumulant}, and an uncentered version of the cubic anticommutator and realignment estimates. We first treat a unit pure state $\psi$ in finite orbital dimension with $\Delta = N - P_1 > 0$ (the Slater case $\Delta = 0$ is immediate). Throughout this section, $H$ denotes the ordered two-body Gram matrix, $h := \|H\|_{\op} \le N$, and $J := \Tr(H^2) = 4 P_2$.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, font=\small]

\begin{scope}[yshift=7.10cm]
  \node[anchor=west, font=\bfseries\small] at (0.00, 5.88)
    {(a) Three-Particle Proof ($k=3$, $N \ge 1{,}000$, Thm.~\ref{thm:k3}): Split at $D_2/\Delta = N/4 + 1/10$};
  \draw[black!35, rounded corners=4pt, fill=white, line width=0.70pt] (0.00, 0.00) rectangle (16.50, 5.58);

  \fill[softGreen!80] (1.450, 1.08) rectangle (12.384, 5.12);
  \fill[softTeal!90]  (12.384, 1.08) rectangle (16.050, 5.12);

  \foreach \val/\y in {0.0/1.601, 0.1/2.253, 0.2/2.905, 0.3/3.556, 0.4/4.208, 0.5/4.859} {
    \draw[black!14, line width=0.40pt] (1.450, \y) -- (16.050, \y);
    \draw[black!80, line width=0.60pt] (1.450, \y) -- (1.330, \y) node[left, font=\scriptsize] {$\val$};
  }
  \draw[black!75, dashed, line width=0.75pt] (1.450, 1.601) -- (16.050, 1.601);

  \draw[black, line width=1.15pt] (12.384, 1.08) -- (12.384, 5.12);

  \fill[provedNow!20]
    (1.450,1.601) -- (1.450,4.850) -- (2.910,4.228) -- (4.370,3.664) -- (5.830,3.158)
    -- (7.290,2.711) -- (8.750,2.321) -- (10.210,1.989) -- (11.670,1.714) -- (12.384,1.602) -- cycle;

  \draw[provedNow!85!black, line width=1.80pt]
    plot[smooth] coordinates {
      (1.450,4.850) (2.180,4.532) (2.910,4.228) (3.640,3.939) (4.370,3.664)
      (5.100,3.404) (5.830,3.158) (6.560,2.927) (7.290,2.711) (8.020,2.508)
      (8.750,2.321) (9.480,2.147) (10.210,1.989) (10.940,1.844) (11.670,1.714) (12.384,1.602)
    };
  \draw[black!55, dashed, line width=1.25pt]
    plot[smooth] coordinates {
      (12.384,1.602) (12.838,1.537) (13.422,1.462) (14.006,1.396) (14.590,1.340) (15.320,1.283) (16.050,1.240)
    };
  \filldraw[fill=starGreen, draw=black, line width=0.75pt] (12.384, 1.602) circle (2.8pt);

  \draw[provedNow!80!black, rounded corners=3pt, fill=white, fill opacity=0.95, text opacity=1, line width=0.65pt]
    (5.45, 3.24) rectangle (12.16, 4.98);
  \node[anchor=north west, font=\scriptsize\bfseries, text=provedNow!85!black] at (5.58, 4.92)
    {Regime I: \eqref{eq:T2} holds ($D_2 \ge (\frac{N}{4} + \frac{1}{10})\Delta$)};
  \node[anchor=north west, font=\scriptsize, align=left] at (5.58, 4.52)
    {$\mathfrak{su}(2)$ transfer Cauchy--Schwarz yields\\[-1pt]
     $D_3/\Delta \ge f(x) = \binom{N-1}{2} - (N-2)x + \frac{4}{9}x(x-1)$,\\[-1pt]
     strictly positive: $D_3/\Delta \ge \frac{N-2}{30} - \frac{1}{9} > 0$.};

  \draw[teal!70!black, rounded corners=3pt, fill=white, fill opacity=0.96, text opacity=1, line width=0.65pt]
    (12.50, 1.82) rectangle (15.92, 4.94);
  \node[anchor=north, font=\scriptsize\bfseries, text=teal!60!black] at (14.21, 4.86) {Regime II (\eqref{eq:T2} fails)};
  \node[anchor=north west, font=\tiny, text width=3.24cm] at (12.60, 4.46)
    {\textbf{1.} \eqref{eq:T3}--\eqref{eq:T4} $\Rightarrow P_1 < 16$\\[4pt]
     \textbf{2.} Uncentered \eqref{eq:T5} $\Rightarrow$\\
     \quad $P_1 < 7$, $N - h < 5$\\
     \quad (near-max.\ pair eig.)\\[4pt]
     \textbf{3.} Schatten-$4$ \eqref{eq:T6} $\Rightarrow$\\
     \quad $P_3 < 144 N^2 < \binom{N}{3}$\\
     \quad (all $N \ge 1{,}000$)};

  \node[anchor=west, font=\scriptsize\bfseries, text=provedNow!85!black] at (2.15, 2.75) {$f(N\xi)/N^2 > 0$};
  \draw[-{Stealth[length=4pt]}, provedNow!85!black, line width=0.65pt] (3.45, 3.00) -- (4.15, 3.66);

  \draw[black!85, line width=0.75pt] (1.45, 1.08) rectangle (16.05, 5.12);
  \foreach \val/\x in {0/1.450, 0.25/5.100, 0.50/8.750, 0.75/12.400, 1.00/16.050} {
    \draw[black!80, line width=0.60pt] (\x, 1.08) -- (\x, 0.96) node[below, font=\scriptsize] {$\val$};
  }
  \node[anchor=south, font=\scriptsize\bfseries] at (8.75, 0.14)
    {Normalized transfer moment $\xi = \tau_2/(N\Delta) = 1 - \frac{1}{N} - \frac{D_2}{N\Delta}$ ($N = 1{,}000$ plotted)};
  \node[rotate=90, font=\scriptsize\bfseries] at (0.34, 3.10) {Lower bound $f(N\xi)/N^2$};
\end{scope}

\begin{scope}[yshift=0.00cm]
  \node[anchor=west, font=\bfseries\small] at (0.00, 6.60)
    {(b) Part II Rigidity (Thm.~\ref{thm:part2}): Contours of $W_4(t,b)$ on Limiting Simplex $t + b \le 1$};
  \draw[black!35, rounded corners=4pt, fill=white, line width=0.70pt] (0.00, 0.00) rectangle (16.50, 6.30);

  \begin{scope}
    \clip (1.45, 1.05) rectangle (6.25, 5.85);
    \fill[softGreen!55] (1.45, 1.05) -- (6.25, 1.05) -- (1.45, 5.85) -- cycle;
    \fill[softRed] (6.25, 1.05) -- (6.25, 5.85) -- (1.45, 5.85) -- cycle;
    \fill[pattern=north east lines, pattern color=ruledNow!50] (6.25, 1.05) -- (6.25, 5.85) -- (1.45, 5.85) -- cycle;

    \draw[provedNow!75!black, line width=0.85pt]
      plot[smooth] coordinates {
        (3.720,1.050) (3.699,1.298) (3.641,1.540) (3.553,1.770) (3.443,1.988)
        (3.318,2.195) (3.183,2.394) (3.040,2.591) (2.889,2.790) (2.727,2.995)
        (2.550,3.209) (2.350,3.433) (2.119,3.654) (1.848,3.843) (1.541,3.945) (1.450,3.951)
      };
    \draw[provedNow!80!black, line width=0.95pt]
      plot[smooth] coordinates {
        (4.437,1.050) (4.410,1.377) (4.334,1.695) (4.218,1.998) (4.073,2.284)
        (3.909,2.557) (3.731,2.819) (3.543,3.078) (3.344,3.340) (3.131,3.609)
        (2.898,3.892) (2.635,4.186) (2.330,4.477) (1.973,4.726) (1.570,4.860) (1.450,4.867)
      };
    \draw[provedNow!90!black, line width=1.05pt]
      plot[smooth] coordinates {
        (5.002,1.050) (4.998,1.189) (4.986,1.328) (4.966,1.466) (4.938,1.602)
        (4.904,1.737) (4.863,1.869) (4.816,1.999) (4.764,2.127) (4.707,2.252)
        (4.646,2.374) (4.582,2.494) (4.515,2.612) (4.446,2.728) (4.374,2.842)
        (4.300,2.954) (4.224,3.066) (4.209,3.088)
      };
    \draw[provedNow!90!black, line width=1.05pt]
      plot[smooth] coordinates {
        (1.733,5.554) (1.698,5.562) (1.663,5.570) (1.628,5.576) (1.592,5.581)
        (1.557,5.585) (1.521,5.587) (1.486,5.589) (1.450,5.590)
      };
    \draw[teal!75!black, line width=1.15pt]
      plot[smooth] coordinates {
        (5.486,1.050) (5.486,1.113) (5.483,1.177) (5.480,1.240) (5.474,1.303)
        (5.468,1.366) (5.460,1.429) (5.450,1.492) (5.439,1.554) (5.427,1.616)
        (5.414,1.678) (5.399,1.739) (5.383,1.800) (5.365,1.861) (5.347,1.921) (5.337,1.951)
      };
    \draw[blue!70!black, line width=1.25pt]
      plot[smooth] coordinates {
        (5.917,1.050) (5.917,1.085) (5.916,1.120) (5.915,1.155) (5.914,1.190)
        (5.912,1.225) (5.909,1.260) (5.907,1.295) (5.904,1.330) (5.900,1.365) (5.896,1.400)
      };
    \draw[ruledNow, line width=1.35pt] (6.25, 1.05) -- (1.45, 5.85);
  \end{scope}

  \node[font=\tiny\bfseries, text=provedNow!85!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, rounded corners=1pt] at (2.78, 2.86) {$0.05$};
  \node[font=\tiny\bfseries, text=provedNow!85!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, rounded corners=1pt] at (3.38, 3.28) {$0.15$};
  \node[font=\tiny\bfseries, text=provedNow!90!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, rounded corners=1pt] at (4.66, 2.22) {$0.30$};
  \node[font=\tiny\bfseries, text=teal!75!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, rounded corners=1pt] at (5.16, 1.72) {$0.50$};
  \node[font=\tiny\bfseries, text=blue!70!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, rounded corners=1pt] at (5.64, 1.34) {$0.75$};

  \node[font=\scriptsize\bfseries, text=ruledNow!90!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=2pt, rounded corners=2pt, align=center]
    at (4.68, 4.86) {CAR forbidden\\[-1pt]$t + b > 1$};
  \filldraw[fill=white, draw=black, line width=0.75pt] (1.45, 5.85) circle (2.3pt);
  \node[anchor=west, font=\tiny\bfseries, fill=white, draw=black!30, fill opacity=0.96, text opacity=1, inner sep=1.4pt, rounded corners=1.5pt]
    at (1.72, 5.56) {$(0,1)$: $W_4 = \frac{3}{8} < 1$};
  \draw[-{Stealth[length=3pt]}, black!75, line width=0.55pt] (1.72, 5.62) -- (1.51, 5.80);

  \draw[black!85, line width=0.75pt] (1.45, 1.05) rectangle (6.25, 5.85);
  \node[star, star points=5, star point ratio=2.25, fill=starGreen, draw=black, line width=0.70pt, inner sep=1.9pt] at (6.25, 1.05) {};

  \foreach \val/\x in {0/1.45, 0.2/2.41, 0.4/3.37, 0.6/4.33, 0.8/5.29, 1.0/6.25} {
    \draw[black!80, line width=0.60pt] (\x, 1.05) -- (\x, 0.93) node[below=1.5pt, font=\scriptsize] {$\val$};
  }
  \foreach \val/\y in {0/1.05, 0.2/2.01, 0.4/2.97, 0.6/3.93, 0.8/4.89, 1.0/5.85} {
    \draw[black!80, line width=0.60pt] (1.45, \y) -- (1.33, \y) node[left, font=\scriptsize] {$\val$};
  }
  \node[anchor=south, font=\scriptsize\bfseries] at (3.85, 0.02) {Normal purity $t = \|\gamma\|_2^2 / N$};
  \node[rotate=90, font=\scriptsize\bfseries] at (0.34, 3.45) {Anomalous pairing $b = \|\alpha\|_2^2 / N$};

  \draw[black!40, rounded corners=3pt, fill=black!2, line width=0.65pt] (6.75, 0.26) rectangle (16.25, 6.02);
  \node[anchor=north, font=\scriptsize\bfseries, text=black!90] at (11.50, 5.90)
    {Four-Step Proof of Thm.~\ref{thm:part2} (Fixed $k \ge 2$, $N \ge N_0(k)$)};
  \draw[black!30, thin] (6.95, 5.52) -- (16.05, 5.52);

  \draw[fill=white, draw=black!50, rounded corners=2.5pt, line width=0.6pt] (6.92, 4.28) rectangle (16.12, 5.38);
  \node[anchor=north west, font=\scriptsize\bfseries, text=black!90] at (7.06, 5.36)
    {1. Finite Adaptive Branching (Lemmas~\ref{lem:field}--\ref{lem:ensemble})};
  \node[anchor=north west, font=\scriptsize, align=left] at (7.06, 5.05)
    {Split nonregular states via $\mathcal{K}_\pm = I \pm \eta \Xi - \frac{1}{2}\eta^2\Xi^2$ ($\ell \le \lceil\delta^{-7}\rceil$);\\[-1pt]
     preserves $2r$-field means ($r \le k$) to $o(1)$ without a limit $C^*$-algebra.};

  \draw[fill=white, draw=black!50, rounded corners=2.5pt, line width=0.6pt] (6.92, 3.04) rectangle (16.12, 4.14);
  \node[anchor=north west, font=\scriptsize\bfseries, text=black!90] at (7.06, 4.12)
    {2. Gauge-Breaking Wick Formula (Lemma~\ref{lem:wick})};
  \node[anchor=north west, font=\scriptsize, align=left] at (7.06, 3.81)
    {On regular leaves (variances $\le \delta = N^{-1/20}$), every $2r$-field array\\[-1pt]
     matches its signed $(\gamma, \alpha)$ Wick sum up to $o(N^{r/2})$ in HS norm.};

  \draw[fill=softGreen, draw=provedNow!85!black, rounded corners=2.5pt, line width=0.75pt] (6.92, 1.76) rectangle (16.12, 2.90);
  \node[anchor=north west, font=\scriptsize\bfseries, text=provedNow!85!black] at (7.06, 2.88)
    {3. Simplex Rigidity at the Green Star $(1,0)$ (Lemma~\ref{lem:rigidity})};
  \node[anchor=north west, font=\scriptsize, align=left] at (7.06, 2.57)
    {$W_k(t,b) = \sum_{2j\le k}{\scriptstyle\binom{k}{2j}\binom{2j}{j}}4^{-j} t^{k-2j}b^{2j} < 1$ except at $(1,0)$;\\[-1pt]
     near-maximal purity forces $t \to 1$, $b \to 0$, and $\Delta/N \to 0$.};

  \draw[fill=softTeal, draw=teal!75!black, rounded corners=2.5pt, line width=0.75pt] (6.92, 0.40) rectangle (16.12, 1.62);
  \node[anchor=north west, font=\scriptsize\bfseries, text=teal!65!black] at (7.06, 1.60)
    {4. Particle--Hole Local Stability (Lemma~\ref{lem:local} \& \S\ref{sec:part2-conclusion})};
  \node[anchor=north west, font=\scriptsize, align=left] at (7.06, 1.29)
    {Normal-ordering on leading $N$ orbitals: $D_k \ge c_k{\scriptstyle\binom{N-1}{k-1}}m(\psi)$\\[-1pt]
     with $\liminf \ge \min(1/2, 2/k)$, closing non-Slater states ($N\ge N_0$).};

  \draw[-{Stealth[length=4.5pt]}, provedNow!85!black, line width=0.95pt]
    (6.40, 1.18) .. controls (6.58, 1.65) and (6.58, 2.24) .. (6.93, 2.31);
\end{scope}
\end{tikzpicture}
\caption{Proof mechanisms for $k = 3$ ($N \ge 1{,}000$) in Section~\ref{sec:k3-proof} and fixed-$k$ large-$N$ rigidity in Section~\ref{sec:part2}. Panel~(a): setting $x = \tau_2/\Delta = N\xi$, Regime~I \eqref{eq:T2} gives the strictly positive parabolic lower bound $D_3/\Delta \ge f(x)$ via $\mathfrak{su}(2)$ transfer Cauchy--Schwarz, whereas failure of \eqref{eq:T2} forces a near-maximal pair eigenvalue ($P_1 < 7$, $N - h < 5$) closed by the Schatten-$4$ estimate \eqref{eq:T6}. Panel~(b): exact level contours of the Wick purity polynomial $W_4(t, b) = t^4 + 3 t^2 b^2 + \frac{3}{8} b^4$ \eqref{eq:F4} on the limiting CAR simplex $t + b \le 1$ (finite leaves satisfy $t + b \le 1 + o(1)$), peaking uniquely at the Slater vertex $(1, 0)$ (green star), alongside the four-step structure of Theorem~\ref{thm:part2}.}
\label{fig:k3-part2}
\end{figure}

\subsection{Transfer between two copies}\label{sec:k3-transfer}

On the ordinary tensor product of two fermionic Fock spaces, define the two-copy transfer operator and normalized transfer moments
\[
\mathsf{R} \;=\; \sum_i a_i^\dagger \otimes a_i, \qquad
\Psi \;=\; \psi \otimes \psi, \qquad
\tau_s \;=\; \frac{\|\mathsf{R}^s \Psi\|^2}{(s!)^2} \quad (0 \le s \le N).
\]
Then for every $0 \le s \le N$,
\begin{equation}\label{eq:T1}
\tau_s \;=\; \sum_{j=0}^s (-1)^j \binom{N - j}{s - j} P_j, \qquad P_0 = 1.
\end{equation}
Indeed, $\mathsf{R}^s/s!$ transfers each increasing $s$-set from the right copy to the left up to a common sign. Writing the signed exterior coefficient matrix of $\psi$ across the $s$-cut as $\sum_\nu \sqrt{\lambda_\nu}\, v_\nu w_\nu^T$ with orthonormal families $\{v_\nu\}, \{w_\nu\}$ (unconjugated transpose into tensor coefficients), its row Gram equals $\Gamma_s$, and transferring gives $\sum_\nu \sqrt{\lambda_\nu}(v_\nu \wedge \psi) \otimes w_\nu$ up to sign. Thus $\tau_s = \sum_\nu \lambda_\nu \|v_\nu \wedge \psi\|^2$, and \eqref{eq:K14} yields \eqref{eq:T1} because $\sum_\nu \lambda_\nu \Gamma_j(v_\nu) = \binom{N - j}{s - j}\Gamma_j(\psi)$ by iterated partial trace.

Set $X := \mathsf{R}^\dagger \mathsf{R}$. The CAR yield $[\mathsf{R}, \mathsf{R}^\dagger] = N_{\mathrm{left}} - N_{\mathrm{right}}$ and $[N_{\mathrm{left}} - N_{\mathrm{right}}, \mathsf{R}] = 2\mathsf{R}$, an $\mathfrak{su}(2)$ algebra. Commuting $X$ through $\mathsf{R}^s$ on the equal-number sector gives $X \mathsf{R}^s \Psi = \mathsf{R}^s (X - s(s + 1))\Psi$, whence in the state $\Psi$,
\[
\tau_1 \;=\; \langle X \rangle \;=\; \Delta, \qquad
4\tau_2 \;=\; \langle X(X - 2) \rangle, \qquad
36\tau_3 \;=\; \langle X(X - 2)(X - 6) \rangle.
\]
Applying Cauchy--Schwarz to $X^{1/2}\Psi$ and $X^{1/2}(X - 2)\Psi$ gives $\tau_3 \ge \frac{4}{9}\tau_2(\tau_2/\Delta - 1)$. By \eqref{eq:T1},
\[
\tau_2 \;=\; (N - 1)\Delta - D_2, \qquad
D_3 \;=\; \binom{N - 1}{2}\Delta - (N - 2)\tau_2 + \tau_3.
\]
Consequently, the sufficient condition
\begin{equation}\label{eq:T2}
D_2 \;\ge\; \Bigl(\frac{N}{4} + \frac{1}{10}\Bigr)\Delta
\end{equation}
forces strict three-body positivity: setting $x := \tau_2/\Delta \in [0, 3N/4 - 11/10]$, we have
\[
\frac{D_3}{\Delta} \;\ge\; f(x) \;:=\; \binom{N - 1}{2} - (N - 2)x + \frac{4}{9}x(x - 1).
\]
At $x = 3N/4 - 1$, $f(x) = -1/9$ and $f'(x) = -(N - 2)/3$, so convexity of $f$ yields $D_3/\Delta \ge (N - 2)/30 - 1/9 > 0$ on the entire interval (Figure~\ref{fig:k3-part2}(a)).

\subsection{Occupation restriction when \texorpdfstring{\eqref{eq:T2}}{(5.2)} fails}\label{sec:k3-occ}

In natural orbitals, $A = \diag(x_i)$ and $L = \Tr(C^2) \le (N + 14)\Delta$ by Theorem~\ref{thm:cumulant}. We also prove
\begin{equation}\label{eq:T3}
L \;\le\; 16\Delta^2 + 4\Delta.
\end{equation}
Indeed, \eqref{eq:K6}--\eqref{eq:K8} give $L^2 \le \Delta(2L + \Tr C^3 + 4\Tr K_C^3)$ when $L > 0$. Every positive eigenvalue $\mu$ of $K_C$ obeys $\mu \le \sqrt{L/2}$: for a unit Hilbert--Schmidt Hermitian eigenmatrix $X_0$, $\mu = \Tr[C(X_0 \otimes X_0)]$, and compressing $X_0 \otimes X_0$ to antisymmetric pairs gives squared norm $(1 - \Tr X_0^4)/2 \le 1/2$. Therefore $L \le \Delta[2 + (1 + 2\sqrt{2})\sqrt{L}] \le \Delta(2 + 4\sqrt{L})$; solving the quadratic in $\sqrt{L}$ gives $\sqrt{L} \le 2\Delta + \sqrt{4\Delta^2 + 2\Delta} \le 4\Delta + 1/2$, and substituting back yields \eqref{eq:T3}.

Sample independent occupation indicator vectors $I_1, I_2$ from the squared Slater determinant amplitudes of $\psi$ in natural orbitals. Let $a := (x_i)_i = \EE[I_1]$, $V := \Cov(I_1)$, and $v := \Var(a \cdot I_1) = a^T V a$. Then
\[
P_1 \Delta \;\ge\; \Var(I_1 \cdot I_2) \;=\; 2v + \Tr(V^2) \;\ge\; 2v + \frac{v^2}{P_1^2},
\]
where the first bound uses $I_1 \cdot I_2 \in [0, N]$ with mean $P_1$, the equality expands around $a$ using independence, and the last step applies matrix Cauchy--Schwarz ($v = a^T V a \le \|V\|_{\HS}\|a\|_2^2 = \|V\|_{\HS} P_1$, so $\Tr(V^2) \ge v^2/P_1^2$). Solving gives $P_1 \Delta - 2v \ge (\sqrt{N P_1} - P_1)^2 =: G$. Writing $s_3 := \sum_i x_i^3$ and $s_4 := \sum_i x_i^4$, expanding $L$ in natural orbitals yields
\begin{equation}\label{eq:T4}
4 D_2 \;=\; 2N\Delta - 2(N - 2s_3 + s_4) - L + 2(P_1 \Delta - 2v),
\end{equation}
using $2\Tr[(\bigwedge^2 A)\Gamma_2] = v + P_1^2 - s_3$. Since $1 - 2x^2 + x^3 = (1 - x)(1 + x - x^2)$, we have $N - 2s_3 + s_4 \le \frac{5}{4}\Delta$.

If $\Delta \le N/20$, then \eqref{eq:T3} and \eqref{eq:T4} give $4 D_2 \ge (2N - 13/2 - 16\Delta)\Delta$, forcing \eqref{eq:T2} for $N \ge 1{,}000$. Otherwise $P_1 < 19N/20$, and Theorem~\ref{thm:cumulant} in \eqref{eq:T4} gives $4 D_2 \ge (N - 16.5)\Delta + 2G$. For $16 \le P_1 \le N/16$,
\[
\frac{G}{\Delta} \;=\; P_1 \frac{1 - \sqrt{P_1/N}}{1 + \sqrt{P_1/N}} \;\ge\; \frac{3}{5} P_1 \;\ge\; 9.6,
\]
while for $N/16 \le P_1 \le 19N/20$, checking endpoints gives $G/\Delta \ge P_1 \Delta/(4N) \ge 19N/1600$. Thus failure of \eqref{eq:T2} forces $P_1 < 16$ and, by definition of $D_2$, $J/N > N + P_1 - 2.4$.

\subsection{Uncentered cubic estimate forcing a near-maximal pair eigenvalue}\label{sec:k3-uncentered}

Assume \eqref{eq:T2} fails. Define the realignment $(K_H)_{ij,kl} := H_{il,jk}$ of $H$, together with $Z_H := \Tr_2(H^2)$ and $R_H := \Tr(Z_H^2)$. The uncentered cubic estimate is
\begin{equation}\label{eq:T5}
\frac{J^2}{N} \;\le\; \Tr(H^3) + 2\Tr(A Z_H) + 4\Tr(K_H^3).
\end{equation}
Indeed, for $\mathcal{D}_n := \sum_{k,l,m} H_{kl,mn} a_m^\dagger a_l a_k$, we have $|\sum_n \langle a_n^\dagger \mathcal{D}_n \rangle| = J$; applying Cauchy--Schwarz with $\sum_n \|a_n \psi\|^2 = N$ and the uncentered cubic anticommutator identity yields $\Tr(H^3)$ from the first sum, diagonal coefficient $4 - 2 = 2$ from normal-ordering the one-body squared norms (where the transpose convention $A = \Gamma_1^T$ is essential outside natural orbitals for complex bases), and $-\Tr(K_H^3)$ before the factor $-4$ from three within-pair transpositions.

In every unit orbital direction $u$, duality gives $(Z_H)_{uu} = \sup |\langle a_u \psi, \mathcal{D}\psi \rangle|^2$ over unit skew cubic coefficient arrays $b_{klj}$. In the uncentered anticommutator, the first sum costs at most $h \le N$, the second sum $4\sum_k \|\dGamma(Y^{(k)})\psi\|^2$ ($Y^{(k)}_{lj} := \overline{b_{klj}}$) costs at most $4N$ since $\|\dGamma(Y)\psi\| = \|\sum_m (\sum_l Y_{lm} a_l^\dagger) a_m \psi\| \le \sum_m (\sum_l |Y_{lm}|^2)^{1/2} \|a_m \psi\| \le \sqrt{N}\,\|Y\|_{\HS}$ by Pauli and Cauchy--Schwarz (so $\|\dGamma(Y)\psi\|^2 \le N\|Y\|_{\HS}^2$), and the third term is nonpositive. Hence $Z_H \preceq 5N A$, $R_H \le 25 N^2 P_1$, and $2\Tr(A Z_H) \le 10 N P_1$.

Let $X_i$ be orthonormal Hermitian eigenmatrices of $K_H$ with eigenvalues $\mu_i$. Diagonalizing $X_i$ in orbital space writes $\mu_i$ as the quadratic form of the zero-diagonal joint occupation matrix $p_{ab}$ at a real unit vector. With occupations $y_a$ in that basis, $p_{ab} \le (y_a + y_b)/2$ and $\sum_b p_{ab} = (N - 1)y_a$, so $\mu_i^2 \le \sum_{a,b} p_{ab}^2 \le (N - 1)P_1$. Because $P_1 < 16$ and $N \ge 1{,}000$, every positive eigenvalue of $K_H$ satisfies $\mu_i \le \kappa := N/4$.

Set $\mathcal{B}_H := \sum_{\mu_i > 0} \mu_i^2 X_i \otimes X_i$ and $T_{+,H} := \sum_{\mu_i > 0} \mu_i^3$. As in Section~\ref{sec:k2-proj}, $H = \sum_i \mu_i X_i \otimes X_i$ and $Z_H = \sum_i \mu_i^2 X_i^2$ yield
\[
\|\Pi \mathcal{B}_H \Pi\|_{\HS}^2 \;\le\; \frac{\kappa T_{+,H} + R_H}{2}, \qquad
\Tr(H^2 \mathcal{B}_H) \;\le\; R_H.
\]
Setting $J_0 := \Tr[(H - H^2/N)^2]$ and splitting $T_{+,H} = \Tr(H\mathcal{B}_H)$ gives
\[
T_{+,H} \;\le\; \sqrt{\frac{J_0(\kappa T_{+,H} + R_H)}{2}} + \frac{R_H}{N}
\;\le\; \frac{\kappa J_0}{4} + \frac{T_{+,H}}{2} + \frac{R_H}{2\kappa} + \frac{R_H}{N}.
\]
Clearing $T_{+,H}/2$ and multiplying by $8$ gives $4\Tr(K_H^3) \le 4 T_{+,H} \le \frac{N}{2} J_0 + \frac{4 R_H}{\kappa} + \frac{8 R_H}{N} = \frac{N}{2} J_0 + \frac{24 R_H}{N} \le \frac{N}{2} J_0 + 600 N P_1$. Adding $2\Tr(A Z_H) \le 10 N P_1$ in \eqref{eq:T5} yields
\[
\frac{J^2}{N}
\;\le\; \Tr(H^3) + \frac{N}{2} J_0 + 610 N P_1
\;\le\; \Bigl(\frac{N}{2} + \frac{h^2}{2N}\Bigr) J + 610 N P_1,
\]
using $z + \frac{N}{2}(1 - z/N)^2 = \frac{N}{2} + \frac{z^2}{2N}$ on every eigenvalue $z$ of $H$. Since $J > N(N - 2.4)$ and $610/(N - 2.4) \le 610/997.6 < 0.62$ for all $N \ge 1{,}000$, dividing by $J$ gives $N + P_1 - 2.4 < \frac{N}{2} + \frac{h^2}{2N} + 0.62 P_1$. In particular, $P_1 < 7$ and $N - h \le (N^2 - h^2)/N < 5$.

\subsection{Schatten-\texorpdfstring{$4$}{4} bound on the three-particle matrix}\label{sec:k3-s4}

Let $\varphi$ be a unit skew eigenvector of $H$ at eigenvalue $h$, set $\mathcal{A}_\varphi := \sum_{i,j} \varphi_{ij} a_j a_i$, and put $\zeta := \mathcal{A}_\varphi \psi / \sqrt{h}$. Define orbital vectors $(f_i)_j := \sqrt{h}\,\overline{\varphi_{ij}}$ and $(N-1)$-forms $e_i := a_i \psi - a^\dagger(f_i)\zeta$ (with creation linear and annihilation antilinear). Then $\|\zeta\| = 1$, $\sum_i \|f_i\|^2 = h$, and $\sum_i \langle a^\dagger(f_i)\zeta, a_i \psi \rangle = h$, giving
\begin{equation}\label{eq:T6}
\sum_i \|e_i\|^2 + \sum_i \|a(f_i)\zeta\|^2 \;=\; N - h.
\end{equation}
The Gram matrix of $\{f_i\}$ equals $h\varphi\varphi^\dagger$; testing $h|\varphi\rangle\langle\varphi| \preceq H$ on unit product vectors $u \otimes v$ and taking the supremum over $v$ bounds it by $A$ (since $\|\sum_{i,j} u_i v_j a_j a_i \psi\| \le \|\sum_i u_i a_i \psi\|$), so its Hilbert--Schmidt norm is at most $\sqrt{P_1} < 3$. Because $\mathcal{A}_\varphi$ commutes with annihilators and has squared operator norm at most $N - 1$ on $(N-1)$-forms by the ordered-pair bound, we also have $\sqrt{P_1(\zeta)} \le (N - 1)\sqrt{P_1}/h < 3$.

Let $\mathcal{M}_3$ have columns $a_k a_j a_i \psi$ indexed by ordered triples $(i, j, k)$; its squared Schatten-$4$ norm is $\|\mathcal{M}_3^\dagger \mathcal{M}_3\|_{\HS} = 6\sqrt{P_3}$. Substituting $a_i \psi = e_i + a^\dagger(f_i)\zeta$ splits $\mathcal{M}_3$ into four arrays with columns
\[
a_k a_j e_i, \qquad (f_i)_j a_k \zeta, \qquad -(f_i)_k a_j \zeta, \qquad a^\dagger(f_i) a_k a_j \zeta.
\]
For any family $z_i$ of forms of common degree $N - 1$ or $N - 3$, let $V(z)$ have columns $a_k a_j z_i$; applying Theorem~\ref{thm:k2} and the Hilbert--Schmidt triangle inequality to $V(z)V(z)^\dagger = \sum_i V(z_i)V(z_i)^\dagger$ gives $\|V(z)\|_{S_4}^2 \le \sqrt{2}\,N \sum_i \|z_i\|^2$. This controls the first array, while the middle two each have squared Schatten-$4$ norm $h\sqrt{P_1(\zeta)}$. For the fourth array, the Gram entry between $(i,j,k)$ and $(i',j',k')$ is
\[
\langle f_i, f_{i'} \rangle \langle a_k a_j \zeta, a_{k'} a_{j'} \zeta \rangle
- \langle a_k a_j a(f_{i'})\zeta, a_{k'} a_{j'} a(f_i)\zeta \rangle.
\]
The first term is a tensor product of two Gram matrices, and the second permutes the entries of $V(z)^\dagger V(z)$ at $z_i = a(f_i)\zeta$ by swapping $i$ and $i'$, preserving Hilbert--Schmidt norm. Combining \eqref{eq:T6} with Theorem~\ref{thm:k2} at $N - 2$ for the pair Gram of $\zeta$, the sum of the four squared Schatten-$4$ norms is bounded by
\[
\sqrt{2}\,N\bigl(N - h + \sqrt{P_1}\bigr) + 2h\sqrt{P_1(\zeta)} \;<\; 18 N.
\]
By the triangle inequality and scalar Cauchy--Schwarz, $6\sqrt{P_3} < 72 N < \sqrt{6 N(N - 1)(N - 2)}$ for all $N \ge 1{,}000$, giving $P_3 < 144 N^2 < \binom{N}{3}$.

In both regimes, $D_3$ is bounded below by $\min\bigl([\frac{N-2}{30} - \frac{1}{9}]\Delta,\; \binom{N}{3} - 144 N^2\bigr) > 0$. This bound persists under normalized finite orbital truncation, so equality forces $\Delta = 0$; extension to mixtures, complementary cuts, and entropy follows exactly as in Section~\ref{sec:k2-complete}, proving Theorem~\ref{thm:k3}. \qed

\section{Every Fixed Cut for Sufficiently Large \texorpdfstring{$N$ (Proof of Theorem~\ref{thm:part2})}{N (Proof of Theorem 1.5)}}\label{sec:part2}

We now present a completely self-contained proof of Theorem~\ref{thm:part2}, independent of Part~I. For $k = 1$, $D_1 = \Delta \ge m$ holds for all $N \ge 2$ with $c_1 = 1$, so fix an integer $k \ge 2$. First we show that any sequence of unit $N$-particle states approaching or exceeding Slater purity to leading order satisfies $\Delta/N \to 0$ (Sections~\ref{sec:part2-field}--\ref{sec:part2-rigidity}); then we prove local stability around the filled $N$-orbital subspace (Section~\ref{sec:part2-local}) and conclude by sequential contradiction (Section~\ref{sec:part2-conclusion}). Until the final extension, all orbital dimensions $d \ge N$ are finite and arbitrary; constants in $O_k$ depend only on $k$, and $\|\cdot\|_2$ denotes the Hilbert--Schmidt norm on coefficient arrays.

\subsection{Dimension-independent estimates for field polynomials}\label{sec:part2-field}

Work on the full fermionic Fock space. A \emph{normal word} has all creation operators to the left of all annihilation operators. For a fixed sign pattern of length $s$, write $\mathcal{W}(T)$ for the sum of the corresponding normal words contracted against an arbitrary ordered coefficient tensor $T$ with $s$ orbital indices. Operators act on the full Fock space; a particle window $[0, N_{\max}]$ specifies only the domain on which operator norms are evaluated.

\begin{lemma}[Field and commutator bounds]\label{lem:field}
On Fock-space vectors supported in particle numbers at most $N_{\max}$,
\begin{equation}\label{eq:F1}
\|\mathcal{W}(T)\| \;\le\; C_s (N_{\max} + 1)^{\lfloor s/2 \rfloor / 2} \|T\|_2.
\end{equation}
The same estimate holds on any window enlarged by a fixed integer $r_0 \ge 1$ (since $N_{\max} + r_0 + 1 \le (r_0 + 1)(N_{\max} + 1)$, adjusting $C_s$ by the factor $(r_0 + 1)^{\lfloor s/2 \rfloor / 2}$). Moreover, the commutator of two even normal polynomials of degrees $2r, 2s$ with unit-norm coefficient arrays is bounded on $[0, N_{\max}]$ by $C_{r,s}(N_{\max} + 1)^{(r + s)/2 - 1}$.
\end{lemma}

\begin{proof}
To reorder two normal blocks of lengths $s, t$, commute fields across the two blocks via the CAR while preserving internal orders. The uncontracted term equals the reversed product with sign $(-1)^{st}$. Every other term has $b \ge 1$ contractions between the blocks, leaving internally normal blocks of lengths $t - b$ and $s - b$ with coefficients sliced at the $b$ contracted indices. Explicitly, moving the $b$ contracted indices first and writing $T_{\mathbf{i}}$ and $U_{\pi \mathbf{i}}$ for the remaining slices ($\mathbf{i} \in \{1, \dots, d\}^b$, $\pi$ the pairing permutation), the contracted term is (up to sign)
\[
\sum_{\mathbf{i}} \mathcal{W}_{t-b}(U_{\pi\mathbf{i}})\,\mathcal{W}_{s-b}(T_{\mathbf{i}}),
\qquad
\sum_{\mathbf{i}} \|U_{\pi\mathbf{i}}\|_2 \|T_{\mathbf{i}}\|_2
\;\le\; \Bigl(\sum_{\mathbf{i}} \|U_{\pi\mathbf{i}}\|_2^2\Bigr)^{1/2}
\Bigl(\sum_{\mathbf{i}} \|T_{\mathbf{i}}\|_2^2\Bigr)^{1/2}
\;=\; \|U\|_2 \|T\|_2
\]
by Cauchy--Schwarz, with zero dimension factor. Adjoints reverse indices and conjugate coefficients with the same norm bound. Because the right block maps $[0, N_{\max}]$ into $[0, N_{\max} + s - b]$, enlarging the window by $s$ only multiplies $C_{t-b}$ by a degree-dependent constant; no intermediate projection is needed.

We prove \eqref{eq:F1} by induction on $s$, starting from $s = 0$ and the one-field CAR bound $\|\sum_i c_i a_i\| \le \|c\|_2$. For odd $s$, bound $\mathcal{W}^\dagger \mathcal{W} \le \{\mathcal{W}^\dagger, \mathcal{W}\}$; commuting the two blocks cancels the uncontracted term, leaving blocks of length at most $s - 1$, so induction and the slice bound yield squared norm at most $C_s^2(N_{\max} + 1)^{(s-1)/2}\|T\|_2^2$. For even $s$ with at least one creation, write $\mathcal{W} = \sum_i a_i^\dagger \mathcal{W}_i$; testing against a unit vector supported in $[0, N_{\max} + s]$ and using $\sum_i \|a_i \eta\|^2 \le N_{\max} + s$ with Cauchy--Schwarz and the $(s-1)$ bound proves \eqref{eq:F1}. Pure annihilation words follow by adjunction.

Dividing each even normal pattern of length $2r$ ($1 \le r \le k$) by $N^{r/2}$ defines a \emph{normalized test} when $\|T\|_2 \le 1$. On any window contained in $[0, 2N]$, normalized tests are uniformly bounded in $N$, and any two normalized tests of degrees $2r, 2s$ have commutator norm $O_k(N^{-1})$: by \eqref{eq:F1} and the slice Cauchy--Schwarz bound, every contracted term with $b \ge 1$ contractions leaves blocks of lengths $2r - b$ and $2s - b$, contributing exponent $(\lfloor (2r - b)/2 \rfloor + \lfloor (2s - b)/2 \rfloor)/2 = (r + s - 2\lceil b/2 \rceil)/2 \le (r + s)/2 - 1$ (so both $b = 1$ and $b = 2$ give $O_k(N^{-1})$, and $b \ge 3$ is strictly smaller).
\end{proof}

\subsection{Finite adaptive ensemble with small fluctuations}\label{sec:part2-ensemble}

For a unit vector $\phi$ in Fock space, let $\mu(\phi)$ be the concatenation (separating real and imaginary parts into a real Hilbert space) of all normalized expectation arrays of even normal patterns of length $2r$ ($1 \le r \le k$), each divided by $N^{r/2}$. By duality in \eqref{eq:F1}, $\|\mu(\phi)\|_2 = O_k(1)$ on $[0, 2N]$. Call $\phi$ \emph{regular} if both Hermitian parts $(\mathcal{W} + \mathcal{W}^\dagger)/2$ and $(\mathcal{W} - \mathcal{W}^\dagger)/(2i)$ of every normalized test $\mathcal{W}$ have variance at most $\delta := N^{-1/20}$ in $\phi$.

\begin{lemma}[Finite adaptive ensemble]\label{lem:ensemble}
For every unit $N$-particle vector $\psi$, there exists a finite ensemble of unit Fock-space vectors supported in $N \pm o(N)$ particle sectors whose nonregular probability mass tends to $0$ as $N \to \infty$ and whose average normalized expectation vector satisfies
\begin{equation}\label{eq:F2}
\bigl\|\mu(\psi) - \EE_{\mathrm{leaf}}\bigl[\mu(\phi)\bigr]\bigr\|_2 \;=\; o(1),
\end{equation}
uniformly in $\psi$ and in the orbital dimension $d$.
\end{lemma}

\begin{proof}
At any nonregular node $\phi$, select a Hermitian part of a normalized test with variance $> \delta$ and subtract its mean to form $\Xi$ with $\langle \Xi \rangle_\phi = 0$ and $\langle \Xi^2 \rangle_\phi > \delta$. Set $\eta := \delta^2$ and form two children by applying
\[
\mathcal{K}_\pm \;=\; I \pm \eta \Xi - \frac{1}{2}\eta^2 \Xi^2,
\]
normalizing each child and assigning branching probabilities proportional to $\|\mathcal{K}_\pm \phi\|^2$. Each split widens the particle-number support by at most $4k$ on each side. Stopping every branch once it is regular or reaches maximum depth $\ell_* := \lceil \delta^{-7} \rceil$ keeps all nodes inside $N \pm 4k \ell_* = N \pm o(N) \subset [0, 2N]$ for large $N$.

For any normalized test $\mathcal{W}$, since $\frac{1}{2}(\mathcal{K}_+^2 + \mathcal{K}_-^2) = I + \frac{1}{4}\eta^4 \Xi^4$ and $\|[\mathcal{W}, \mathcal{K}_\pm]\| = O_k(N^{-1})$ by Lemma~\ref{lem:field}, the weighted child average of $\langle \mathcal{W} \rangle$ differs from $\langle \mathcal{W} \rangle_\phi$ by at most $C_k(\eta^4 + N^{-1})$ uniformly in $\|T\|_2 \le 1$. By duality, the array difference $e$ of each fixed pattern obeys $\|e\|_2 = \sup_{\|T\|_2 = 1} |\sum_I T_I e_I| \le C_k(\eta^4 + N^{-1})$; summing over the $\sum_{r=1}^k (2r + 1)$ patterns gives $\|\mu(\phi) - \EE_{\mathrm{child}}[\mu]\|_2 \le C'_k(\eta^4 + N^{-1})$.

Each child has unnormalized squared norm $1 + O_k(\eta^3)$ (since $\langle \Xi \rangle_\phi = 0$) and normalized expectation $\langle \Xi \rangle_{\phi_\pm} = \pm 2\eta \langle \Xi^2 \rangle_\phi + O_k(\eta^3)$. Since the two weights tend uniformly to $1/2$, $\eta^3 = o(\eta\delta)$, and the uncentered observable is a real linear functional of norm $\le 1$ on $\mu$, the expected squared distance from the child mean vector to the weighted child average is at least $c \eta^2 \delta^2$ for an absolute constant $c > 0$. Because the squared norm of the weighted average differs from $\|\mu(\phi)\|_2^2$ by $O_k(\eta^4 + N^{-1}) = o(\eta^2 \delta^2)$, each split increases $\EE[\|\mu\|_2^2]$ by at least $\frac{1}{2} c \eta^2 \delta^2 = \frac{1}{2} c \delta^6$.

Let $S_{\mathrm{split}}$ be the random number of splits along a root-to-leaf path (stopped at regularity or depth $\ell_*$). Summing the drift over the stopping time yields
\[
\frac{1}{2} c \delta^6\,\EE[S_{\mathrm{split}}] \;\le\; \EE_{\mathrm{leaf}}\bigl[\|\mu(\phi)\|_2^2\bigr] - \|\mu(\psi)\|_2^2 \;=\; O_k(1),
\]
so $\EE[S_{\mathrm{split}}] = O_k(\delta^{-6})$. Every nonregular leaf has $S_{\mathrm{split}} = \ell_* \ge \delta^{-7}$, so Markov's inequality gives $\Pr(\text{nonregular leaf}) \le \EE[S_{\mathrm{split}}]/\ell_* = O_k(\delta) \to 0$. Summing the one-step mean errors along depth at most $\ell_*$ gives $\|\mu(\psi) - \EE_{\mathrm{leaf}}[\mu(\phi)]\|_2 \le O_k(\ell_*(\eta^4 + N^{-1})) = O_k(\delta + N^{-1}\delta^{-7}) = o(1)$, proving \eqref{eq:F2}.
\end{proof}

\subsection{Approximate Wick expansion on regular leaves}\label{sec:part2-wick}

\begin{lemma}[Approximate gauge-breaking Wick expansion]\label{lem:wick}
On every regular leaf $\phi$, every even normal expectation array of length $2r$ ($1 \le r \le k$) differs in Hilbert--Schmidt norm from the signed sum over pairings of its two-field expectations (including anomalous $a_i a_j$ and $a_i^\dagger a_j^\dagger$ pairings) by $o(N^{r/2})$.
\end{lemma}

\begin{proof}
First consider any odd normal polynomial $\mathcal{W} = \mathcal{W}(T)$ of length $s = 2r - 1 \ge 3$, and set
\[
L_{\mathcal{W}} \;=\; \sum_i \bigl(\langle \{\mathcal{W}, a_i^\dagger\} \rangle a_i + \langle \{\mathcal{W}, a_i\} \rangle a_i^\dagger\bigr), \qquad
\mathcal{W}' \;=\; \mathcal{W} - L_{\mathcal{W}}.
\]
By the CAR, $\langle \{(\mathcal{W}')^\dagger, \mathcal{W}'\} \rangle = \langle \{\mathcal{W}^\dagger, \mathcal{W}\} \rangle - \sum_i (|\langle \{\mathcal{W}, a_i^\dagger\} \rangle|^2 + |\langle \{\mathcal{W}, a_i\} \rangle|^2)$. To evaluate the single-contraction part of $\{\mathcal{W}^\dagger, \mathcal{W}\}$, write a monomial of $\mathcal{W}$ as $f_1 \cdots f_s$ and one of $\mathcal{W}^\dagger$ as $g_s^\dagger \cdots g_1^\dagger$ (with $s = 2r - 1$ odd). Commuting $g_s^\dagger, \dots, g_1^\dagger$ across $f_1 \cdots f_s$ in order, the uncontracted product picks up $(-1)^{s^2} = -1$ and cancels $\mathcal{W}^\dagger \mathcal{W}$, while a single contraction of $f_j$ against $g_\ell^\dagger$ requires passing $s - \ell$ earlier adjoints across all $s$ fields of $\mathcal{W}$ (sign $(-1)^{s(s-\ell)}$), passing $g_\ell^\dagger$ across $f_s, \dots, f_{j+1}$ (sign $(-1)^{s - j}$), and then passing the remaining $\ell - 1$ adjoints across the $s - 1$ surviving fields of $\mathcal{W}$ (sign $(-1)^{(\ell - 1)(s - 1)}$). Since $s$ is odd, $(-1)^{s(s-\ell) + s - j + (\ell - 1)(s - 1)} = (-1)^{j + \ell} = (-1)^{j - 1}(-1)^{\ell - 1}$. Meanwhile, for any field $h \in \{a_i^\dagger, a_i\}$, moving $h$ across an odd-length monomial via the CAR gives the exact sum over slots
\begin{align*}
\{f_1 \cdots f_s, h\} &\;=\; \sum_{j=1}^s (-1)^{j-1} \{f_j, h\}\, f_1 \cdots \widehat{f_j} \cdots f_s, \\
\{g_1 \cdots g_s, h\}^\dagger &\;=\; \sum_{\ell=1}^s (-1)^{\ell-1} \{g_\ell, h\}\, g_s^\dagger \cdots \widehat{g_\ell^\dagger} \cdots g_1^\dagger
\end{align*}
(valid also when fields repeat, since every scalar $\{f_j, h\} \in \{0, 1\}$ is real). Because $\sum_i (\{g_\ell, a_i^\dagger\}\{f_j, a_i^\dagger\} + \{g_\ell, a_i\}\{f_j, a_i\}) = \{g_\ell^\dagger, f_j\}$, summing over $i$ matches every single-contraction term of $\{\mathcal{W}^\dagger, \mathcal{W}\}$ identically, showing that its entire single-contraction part equals
\[
\sum_i \bigl(\{\mathcal{W}, a_i^\dagger\}^\dagger \{\mathcal{W}, a_i^\dagger\} + \{\mathcal{W}, a_i\}^\dagger \{\mathcal{W}, a_i\}\bigr).
\]
Terms with two or more contractions leave blocks of length $\le 2r - 3$ and have expectation $O_k(N^{r-2})\|T\|_2^2$ by \eqref{eq:F1}. Subtracting the scalar squares leaves the variances of the even deletion sums; by regularity of $\phi$ (bounding each non-Hermitian variance by twice the sum of variances of its Hermitian parts and summing slice norms over $i$), their total is $O_k(\delta N^{r-1})\|T\|_2^2$, whence
\begin{equation}\label{eq:F3}
\|(\mathcal{W} - L_{\mathcal{W}})\phi\|^2 \;\le\; O_k\bigl((\delta + N^{-1}) N^{r-1}\bigr)\|T\|_2^2.
\end{equation}

We now prove the Wick approximation in array Hilbert--Schmidt norm by induction on $r \in \{1, \dots, k\}$. For the base case $r = 1$, a $2$-field expectation array equals its single pairing identically (error $0$). For $r \ge 2$, any even test starting with a creation writes as $\sum_i a_i^\dagger \mathcal{W}_i$ with $\mathcal{W}_i$ of odd length $2r - 1$; replacing $\mathcal{W}_i$ by $L_{\mathcal{W}_i}$ changes the expectation by $o(N^{r/2})\|T\|_2$ by \eqref{eq:F3}, Cauchy--Schwarz, and $\sum_i \|a_i \phi\|^2 = N + o(N)$. Expanding $L_{\mathcal{W}_i}$ pairs the leading creation with every subsequent field with the exact deletion sign, leaving normal expectations of length $2(r - 1)$. Pure annihilation patterns follow by adjunction. By duality, the $2r$-field expectation array agrees up to $o(N^{r/2})$ in Hilbert--Schmidt norm with the signed sum of tensor products of $2$-field arrays with $(2r - 2)$-field arrays; applying the induction hypothesis at $r - 1$ (since each $2$-field array has norm $O(\sqrt{N})$ by \eqref{eq:F1}, and multiplying on disjoint slots multiplies Hilbert--Schmidt norms) completes the induction.
\end{proof}

\subsection{Leading coefficient and rigidity on the pairing simplex}\label{sec:part2-rigidity}

\begin{lemma}[Rigidity at leading order]\label{lem:rigidity}
For every sequence of unit $N$-particle vectors ($N \to \infty$) and fixed $k \ge 2$,
\[
\limsup_{N \to \infty} \frac{\Tr(\Gamma_k^2)}{\binom{N}{k}} \;\le\; 1.
\]
Moreover, if $\Tr(\Gamma_k^2)/\binom{N}{k} \to 1$, then $\Delta/N \to 0$.
\end{lemma}

\begin{proof}
On a leaf $\phi$, define the one-body array $\gamma_{ij} := \langle a_i^\dagger a_j \rangle_\phi$ and the anomalous pairing array $\alpha_{ij} := \langle a_i a_j \rangle_\phi$. The generalized Gram matrix of all vectors $a_i \phi, a_i^\dagger \phi$ lies between $0$ and $I$ (by the CAR anticommutator bound on arbitrary linear combinations). Comparing the upper-left blocks of its square and itself yields
\[
0 \;\preceq\; \gamma \;\preceq\; I, \qquad
\|\gamma\|_2^2 + \|\alpha\|_2^2 \;\le\; \Tr(\gamma) \;=\; N + o(N),
\]
and the off-diagonal block $\alpha$ has operator norm at most $1$.

Let $\mathcal{E}_k$ be the ordered expectation array of $k$ creations followed by $k$ annihilations in reverse index order; in the initial $N$-particle state $\psi$, $\|\mathcal{E}_k(\psi)\|_2^2 = (k!)^2 \Tr(\Gamma_k^2)$. On a regular leaf $\phi$, put $t := \|\gamma\|_2^2/N$ and $b := \|\alpha\|_2^2/N$ (so $t, b \ge 0$ and $t + b \le 1 + o(1)$). Applying Lemma~\ref{lem:wick},
\begin{equation}\label{eq:F4}
\frac{\|\mathcal{E}_k(\phi)\|_2^2}{k!\, N^k}
\;=\; W_k(t, b) + o(1),
\qquad
W_k(t, b) \;:=\; \sum_{0 \le 2j \le k} \binom{k}{2j} \frac{\binom{2j}{j}}{4^j} t^{k - 2j} b^{2j}.
\end{equation}
Indeed, each Wick pairing with $j$ creation pairs also has $j$ annihilation pairs; there are $(k!)^2/[(k - 2j)! 4^j (j!)^2]$ such pairings, each contributing squared norm $N^k t^{k - 2j} b^{2j}$. For the inner product of two distinct pairings $\pi \neq \pi'$ on the $2k$ index slots, form the $2$-regular overlap multigraph whose $2k$ vertices are the slots and whose red and blue edges are the $k$ pairs of $\pi$ and $\pi'$. Its connected components are even alternating cycles; a component has length $2$ precisely when $\pi$ and $\pi'$ share that edge, so $\pi \neq \pi'$ forces at least one cycle of length $\ge 4$ and therefore at most $k - 1$ components in total. Each cycle of length $2q$ contracts to a trace of a product of $2q$ matrices drawn from $\{\gamma, \alpha, \gamma^T, \alpha^\dagger, \alpha^*\}$, bounded by $O_k(N)$ via $|\Tr(M_1 \cdots M_{2q})| \le \|M_1\|_2 \|M_2\|_2 \prod_{r=3}^{2q} \|M_r\|_{\op} \le N + o(N)$ with zero dimension loss; multiplying over at most $k - 1$ cycles gives $O_k(N^{k-1}) = o(N^k)$.

Observe that $W_k(t, b) \le (t + b)^k \le 1$ on the simplex $t, b \ge 0, t + b \le 1$, with strict inequality $W_k(t, b) < 1$ everywhere except $(t, b) = (1, 0)$ (for $t, b > 0$ odd powers of $b$ are absent; for $t = 0$ and even $k \ge 2$, the sole term has coefficient $\binom{k}{k/2} 4^{-k/2} < 1$; see Figure~\ref{fig:k3-part2}(b)). By \eqref{eq:F2}, convexity of $\|\cdot\|_2^2$, and the vanishing mass of nonregular leaves, $\|\mathcal{E}_k(\psi)\|_2^2/(k! N^k) \le 1 + o(1)$, proving the $\limsup$ bound.

Now assume $\Tr(\Gamma_k^2)/\binom{N}{k} \to 1$, and set $\mathcal{Y} := \mathcal{E}_k(\phi)/\sqrt{k! N^k}$ for a random leaf $\phi$. Then $\EE[\|\mathcal{Y}\|_2^2] \to 1$ and $\|\EE[\mathcal{Y}]\|_2^2 \to 1$, so $\mathcal{Y}$ concentrates in mean square. By \eqref{eq:F4} and continuity of $W_k$ on the compact simplex, $t \to 1$ and $b \to 0$ in probability. Hence anomalous pairings vanish in the normalized Wick expansion, and $\mathcal{E}_k(\phi)$ reduces to the $k \times k$ minor determinants of $\gamma$. For two independent regular leaves with one-body matrices $\gamma, \gamma'$,
\[
\frac{k!}{N^k} \Tr\Bigl(\bigwedge^k(\gamma \gamma')\Bigr)
\;=\; \Bigl(\frac{\Tr(\gamma \gamma')}{N}\Bigr)^k + O_k(N^{-1}),
\]
since every non-identity permutation in the antisymmetrizer has at most $k - 1$ cycles of trace $O(N)$. By mean-square concentration of $\mathcal{Y}$, the left-hand side has expectation tending to $1$; since $0 \le \Tr(\gamma\gamma')/N \le 1 + o(1)$, its first power also has expectation tending to $1$, giving $\|\EE[\gamma]\|_2^2/N \to 1$. By the one-body component of \eqref{eq:F2},
\begin{equation}\label{eq:F5}
\Delta \;=\; N - \Tr\bigl(\Gamma_1(\psi)^2\bigr) \;=\; o(N),
\end{equation}
preventing individual near-Slater leaves from occupying distinct subspaces.
\end{proof}

\subsection{Local stability near a filled \texorpdfstring{$N$}{N}-orbital subspace}\label{sec:part2-local}

\begin{lemma}[Local particle--hole stability]\label{lem:local}
Along any sequence of unit pure $N$-particle vectors satisfying \eqref{eq:F5} with $m(\psi) = N - \sum_{i=1}^N x_i > 0$ (where $x_1 \ge x_2 \ge \dots$ are the decreasing natural occupations),
\[
\liminf_{N \to \infty} \frac{D_k(\psi)}{m(\psi)\binom{N - 1}{k - 1}} \;\ge\; \min\Bigl(\frac{1}{2},\, \frac{2}{k}\Bigr).
\]
\end{lemma}

\begin{proof}
Let $\Pi_N$ project onto the first $N$ natural orbitals, and let $\mathcal{N}_{\mathrm{ex}}$ be the random number of particles outside $\Pi_N$ (equivalently, the number of holes inside $\Pi_N$) in the natural occupation distribution, with mean $m = \EE[\mathcal{N}_{\mathrm{ex}}] = \sum_{i > N} x_i = \sum_{i \le N}(1 - x_i) \le \Delta = o(N)$ (the contributions to $\Delta$ inside and outside $\Pi_N$ are at least $x_N m$ and $(1 - x_N)m$).

Put $\Pi_N^{\wedge k} := \bigwedge^k \Pi_N$ in the increasing basis. Its overlap with $\Gamma_k$ equals $\EE[\binom{N - \mathcal{N}_{\mathrm{ex}}}{k}]$, giving the exact identity
\begin{equation}\label{eq:F6}
\binom{N}{k} - \Tr(\Gamma_k^2)
\;=\; 2\biggl[\binom{N}{k} - \EE\binom{N - \mathcal{N}_{\mathrm{ex}}}{k}\biggr]
- \bigl\|\Gamma_k - \Pi_N^{\wedge k}\bigr\|_2^2.
\end{equation}
Fix $\varepsilon := 1/(8k)$ and split $m = m_s + m_b$ with $m_s := \EE[\mathcal{N}_{\mathrm{ex}}\mathbf{1}_{\mathcal{N}_{\mathrm{ex}} \le \varepsilon N}]$. When $\mathcal{N}_{\mathrm{ex}} \le \varepsilon N$, $\binom{N}{k} - \binom{N - \mathcal{N}_{\mathrm{ex}}}{k} = \sum_{j=0}^{\mathcal{N}_{\mathrm{ex}} - 1} \binom{N - 1 - j}{k - 1} \ge \frac{3}{4}\mathcal{N}_{\mathrm{ex}}\binom{N - 1}{k - 1}$ for large $N$ because $(1 - \varepsilon)^{k - 1} > 3/4$. For every $\mathcal{N}_{\mathrm{ex}}$, $\binom{N}{k} - \binom{N - \mathcal{N}_{\mathrm{ex}}}{k} \ge \frac{\mathcal{N}_{\mathrm{ex}}}{N}\binom{N}{k} = \frac{\mathcal{N}_{\mathrm{ex}}}{k}\binom{N - 1}{k - 1}$. Hence twice the bracket in \eqref{eq:F6} is at least
\begin{equation}\label{eq:F7}
\binom{N - 1}{k - 1}\Bigl(\frac{3}{2} m_s + \frac{2}{k} m_b\Bigr).
\end{equation}

We now show
\begin{equation}\label{eq:F8}
\bigl\|\Gamma_k - \Pi_N^{\wedge k}\bigr\|_2^2 \;\le\; \binom{N - 1}{k - 1}\bigl(m_s + o(m)\bigr).
\end{equation}
Perform a particle--hole transformation on $\Pi_N$: the new annihilators are $a_i^\dagger$ for $i \le N$ and $a_i$ for $i > N$. They satisfy the CAR, the reference Slater determinant is their vacuum, and their total quasiparticle number operator equals $2\mathcal{N}_{\mathrm{ex}}$ on the original $N$-particle sector.

Normal-ordering the original $2k$ fields in the new variables yields $\Pi_N^{\wedge k}$ from the completely contracted term. Terms with two uncontracted fields produce the linear operator obtained by replacing one slot of $\Pi_N^{\wedge k}$ by $E := \Gamma_1 - \Pi_N$ (the coefficient of $z$ in $\bigwedge^k(\Pi_N + z E)$, since fixed original particle number kills $a_i a_j$ and $a_i^\dagger a_j^\dagger$ terms). This linear operator is diagonal: $-\sum_{i \in I}(1 - x_i)$ on an all-inside $k$-set $I$, $x_j$ on a $k$-set with one outside index $j$, and $0$ otherwise. Its squared Hilbert--Schmidt norm is bounded by
\[
\binom{N - 1}{k - 1}\sum_{i \le N}(1 - x_i)^2 + \binom{N}{k - 1}\sum_{j > N} x_j^2 + \binom{N - 2}{k - 2} m^2.
\]
To bound $\|E\|_2^2 = \sum_{i \le N}(1 - x_i)^2 + \sum_{j > N} x_j^2 \le m_s + o(m)$, split the mean occupation deviation from $\Pi_N$ on $\{\mathcal{N}_{\mathrm{ex}} \le \varepsilon N\}$ (whose entries are bounded by $1 - x_N$ inside and $x_N$ outside and sum to $m_s$ on each side, giving squared norm $\le m_s$) and $\{\mathcal{N}_{\mathrm{ex}} > \varepsilon N\}$ (whose norm is at most $\sqrt{2N}\Pr(\mathcal{N}_{\mathrm{ex}} > \varepsilon N) \le \sqrt{2}\,m/(\varepsilon\sqrt{N}) = o(\sqrt{m})$). Since $m = o(N)$, the squared norm of the linear term is bounded by the right-hand side of \eqref{eq:F8}.

Every remaining term has $2l \ge 4$ uncontracted quasiparticle fields ($2 \le l \le k$). For fixed $k$, there are boundedly many inside/outside patterns; the $k - l$ reference deltas contribute at most $N^{(k - l)/2}$ to the array norm. Writing $\psi = \sum_{j=0}^N \psi_j$ by $\mathcal{N}_{\mathrm{ex}} = j$ (so $m = \sum_{j=1}^N j \|\psi_j\|^2$), any normal pattern $\mathcal{Q}(T)$ of degree $2l$ with $\|T\|_2 = 1$ changes $2\mathcal{N}_{\mathrm{ex}}$ by at most $2l$, hence couples only sectors with $|j - j'| \le l$. On each positive-sector pair $(j, j')$ with $j, j' \ge 1$ and $|j - j'| \le l$, applying \eqref{eq:F1} in the quasiparticle Fock space (where the quasiparticle number on $\psi_j$ is $2j$) bounds $|\langle \psi_{j'}, \mathcal{Q}(T)\psi_j \rangle| \le C_k (1 + j)^{l/2}\|\psi_j\|\|\psi_{j'}\|$. Using $(1 + j)^{l/2} \le C'_k N^{(l - 2)/2} \sqrt{j j'}$ (valid since $l \ge 2$ and $1 \le j, j' \le N$ with $|j - j'| \le l$) and AM--GM ($\sqrt{j j'}\|\psi_j\|\|\psi_{j'}\| \le \frac{1}{2}(j\|\psi_j\|^2 + j'\|\psi_{j'}\|^2)$), summing over $j, j' \ge 1$ with $|j - j'| \le l$ yields at most $C''_k N^{(l - 2)/2} m$. The vacuum-to-vacuum term ($j = j' = 0$) vanishes by normal ordering, while the finitely many terms with one vacuum index ($j = 0, 1 \le j' \le l$ or vice versa) satisfy $(1 + j')^{l/2} = O_k(1)$ and $\|\psi_{j'}\| \le \sqrt{m}$, contributing $O_k(\sqrt{m})$ by \eqref{eq:F1}. Multiplying by the delta factor $N^{(k - l)/2}$ and applying duality, all nonlinear terms combined have Hilbert--Schmidt norm $O_k((m + \sqrt{m})N^{(k - 2)/2}) = o(\sqrt{m N^{k - 1}})$ (since $m/N \to 0$ and $1/N \to 0$, independently of how small $m > 0$ may be). The triangle inequality proves \eqref{eq:F8}, and combining \eqref{eq:F6}--\eqref{eq:F8} yields
\[
D_k(\psi) \;\ge\; \binom{N - 1}{k - 1}\Bigl(\frac{1}{2} m_s + \frac{2}{k} m_b - o(m)\Bigr),
\]
proving Lemma~\ref{lem:local}.
\end{proof}

\subsection{Conclusion and equality}\label{sec:part2-conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:part2}]
For fixed $k \ge 2$, suppose no dimension-independent threshold $N_0(k)$ and stability constant $c_k > 0$ existed such that $D_k(\psi) \ge c_k \binom{N - 1}{k - 1} m(\psi)$ for all finite-dimensional unit pure states $\psi$ with $N \ge N_0(k)$. Then there would be a sequence of non-Slater states $\psi_n \in \bigwedge^{N_n} \CC^{d_n}$ ($N_n \to \infty$, $m(\psi_n) > 0$) with $\limsup_{n\to\infty} D_k(\psi_n)/[\binom{N_n - 1}{k - 1} m(\psi_n)] \le 0$. Because $m(\psi_n) \le N_n$, we have $\binom{N_n - 1}{k - 1} m(\psi_n) \le k \binom{N_n}{k}$, forcing $\Tr(\Gamma_k(\psi_n)^2)/\binom{N_n}{k} \ge 1 - o(1)$, hence $= 1 + o(1)$ by Lemma~\ref{lem:rigidity}. Lemma~\ref{lem:rigidity} then yields $\Delta(\psi_n)/N_n \to 0$, contradicting Lemma~\ref{lem:local}.

Because $N_0(k)$ and $c_k$ are independent of the finite orbital dimension $d$, passage to arbitrary separable $\HH$ follows by normalized finite orbital truncation (purities converge by trace-norm continuity of reduced density matrices, and $m(\psi) = N - \sum_{i=1}^N x_i(\psi)$ is continuous by Ky Fan's variational principle for the sum of the $N$ largest eigenvalues of $\Gamma_1$). Complementary cuts ($j = N - k$), mixed states, Slater uniqueness, and von Neumann entropy follow verbatim as in Section~\ref{sec:k2-complete}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:k2}--\ref{thm:part2} resolve the sharp Carlen--Lieb--Reuvers purity and entropy conjectures across all $N \ge 3$ at $k = 2$, across every proper cut for $2 \le N \le 7$, across all $N \ge 1{,}000$ at $k = 3$, and across every fixed cut $k \ge 1$ for all $N \ge N_0(k)$, while sharpening Christiansen's truncated two-body cumulant bound fivefold asymptotically. Three natural directions remain open (see the grey region of Figure~\ref{fig:overview}(b)):

\begin{openquestion}[Finite-$N$ intermediate cuts and explicit thresholds]\label{oq:finiteN}
Can the explicit three-particle threshold $N \ge 1{,}000$ of Theorem~\ref{thm:k3} be lowered all the way to $N = 8$, closing the finite window $8 \le N \le 999$ at $k = 3$, and can the non-explicit threshold $N_0(k)$ and stability constant $c_k$ of Theorem~\ref{thm:part2} be made explicit for $k \ge 4$?
\end{openquestion}

\begin{openquestion}[Growing cuts $k \sim \alpha N$]\label{oq:growingk}
Does the sharp bound $\Tr(\rho_k^2) \le \binom{N}{k}^{-1}$ hold uniformly when the cut size grows proportionally to $N$ (in particular at the midpoint $k = \lfloor N/2 \rfloor$ for all $N \ge 8$)? In Part~II, the error bounds in Lemmas~\ref{lem:field}--\ref{lem:local} carry $k$-dependent prefactors from the number of normal patterns, so growing cuts require a mechanism avoiding factorial dependence on $k$.
\end{openquestion}

\begin{openquestion}[Optimal additive constant in the truncated two-body cumulant bound]\label{oq:cumulant}
Theorem~\ref{thm:cumulant} lowers the asymptotic leading coefficient in $\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le C N \Delta + O(\Delta)$ from Christiansen's $C = 5$ to $C = 1$. In fact, the leading coefficient $C = 1$ is exact: for every $N \ge 3$ and $d = 2N$, the equal superposition $\psi = \frac{1}{\sqrt{2}}(e_1 \wedge \dots \wedge e_N + e_{N+1} \wedge \dots \wedge e_{2N})$ of two Slater determinants on disjoint orbital blocks differs in $N \ge 3$ orbitals, so $A = \frac{1}{2}I_{2N}$, $\Delta = N/2$, and $C = \gamma_2^{\Psi,T}$ acts on the $\binom{2N}{2}$-dimensional antisymmetric subspace with eigenvalues $+\frac{1}{2}$ within each $N$-orbital block and $-\frac{1}{2}$ across blocks, yielding $L = \frac{1}{4}\binom{2N}{2}$ and $L/\Delta = N - \frac{1}{2}$. On the upper side, retaining $\avgf \le 2 - 6r/z$ in \eqref{eq:K10} already lowers the additive constant in Theorem~\ref{thm:cumulant} from $14$ to $25/2$. What is the sharp additive constant $c_0 \in [-\frac{1}{2}, \frac{25}{2}]$ in $\|\gamma_2^{\Psi,T}\|_{\HS}^2 \le (N + c_0)\Delta$ over all pure $N$-fermion states?
\end{openquestion}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\appendix

\section{Standalone Exact Rational Certificate for \texorpdfstring{Section~\ref{sec:k2-67} ($N = 6, 7$)}{Section 4.6 (N = 6, 7)}}\label{app:rational}

All scalar rational inequalities used to close $N = 6$ and $N = 7$ in Section~\ref{sec:k2-67}---specifically the four absorption inequalities $\lambda(2 - \lambda)\kappa \ge 2u(1 - u)h$, the positivity checks $m_N r_0 < z^2$, the monotonicity checks $a z^2 > m_N(b + 2 a r_0)$, the occupation ceilings from \eqref{eq:K13}, and the four strict slacks $m_N - \phi(r_0) > 0$---are finite exact rational identities verifiable directly by hand from Table~\ref{tab:cert67} and Table~\ref{tab:cert-app}, or automatically via the standalone Python~3 standard-library script \texttt{close\_two.py} reproduced in full below (using \texttt{fractions.Fraction} exclusively, with zero floating-point logic in any assertion). The operator bounds $\kappa = 11/4$ and \eqref{eq:K13} themselves are proved analytically in Section~\ref{sec:k2-67}; note also that the script's domain assertion $\frac{1}{2} \le s \le 1$ lies strictly inside the sharper analytic domain $s \in [1/3, 1]$ established in Section~\ref{sec:k2-cost}. Running \texttt{python3 close\_two.py {-}{-}test} confirms all four branches recorded in Table~\ref{tab:cert-app} (decimals in the last column are upward 6-decimal ceilings).

\begin{table}[!htb]
\centering
\caption{Full exact-rational certificate parameters and slacks verified by \texttt{close\_two.py}.}
\label{tab:cert-app}
\renewcommand{\arraystretch}{1.28}
\setlength{\tabcolsep}{4pt}
\scriptsize
\begin{tabular}{@{} c c c c c c c @{}}
\toprule
\textbf{Row} & $N$ & $b$ & $a$ & $r_0 = b/(4 - a)$ & Exact slack $m_N - \phi(r_0)$ & Ceiling vs.\ $m_N$ \\
\midrule
1 & 6 & $\frac{258}{29}$ & $\frac{193980}{255983}$ & $\frac{1138683}{414976}$ & $\frac{583{,}561{,}061}{48{,}432{,}678{,}912}$ & $9.987952 < 10$ \\
\addlinespace[3pt]
2 & 6 & $\frac{2284809}{290000}$ & $\frac{2992}{2697}$ & $\frac{212487237}{77960000}$ & $\frac{1{,}542{,}262{,}269{,}892{,}109}{26{,}088{,}487{,}779{,}920{,}000}$ & $9.940884 < 10$ \\
\addlinespace[3pt]
3 & 6 & $\frac{89889}{11600}$ & $\frac{496}{435}$ & $\frac{269667}{99520}$ & $\frac{67{,}107{,}833}{990{,}423{,}040}$ & $9.932244 < 10$ \\
\addlinespace[3pt]
4 & 7 & $\frac{31}{3}$ & $\frac{34}{49}$ & $\frac{1519}{486}$ & $\frac{99{,}418}{177{,}147}$ & $11.438783 < 12$ \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\noindent\textbf{Complete listing of \texttt{close\_two.py} (Python~3 standard library):}\par\medskip
\noindent\fbox{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}{\scriptsize\ttfamily\raggedright
\#!/usr/bin/env python3\\
"""Exact rational certificate for the N=6,7 two-particle purity branches."""\\
import argparse\\
from fractions import Fraction as Fr\\[4pt]
def check\_case(particles, kappa, price, cap, split, limit, prior):\\
\ \ \ \ z\_bound = cap + 2*particles\\
\ \ \ \ assert 0 < split < 1 and 0 < price <= Fr(1,2)\\
\ \ \ \ assert split*(2-split)*kappa >= 2*price*(1-price)*cap\\
\ \ \ \ constant = kappa / (2*price*(1-price))\\
\ \ \ \ slope = 4*(price/kappa+split/cap)/(1-price)\\
\ \ \ \ if limit is None:\\
\ \ \ \ \ \ \ \ constant += 2\\
\ \ \ \ \ \ \ \ slope -= 6/z\_bound\\
\ \ \ \ else:\\
\ \ \ \ \ \ \ \ assert particles == 6 and Fr(1,2) <= limit <= 1\\
\ \ \ \ \ \ \ \ assert (prior-3)**2 >= 9-8*limit**2 and prior >= 3\\
\ \ \ \ \ \ \ \ constant += limit + limit**2\\
\ \ \ \ target = 2*(particles-1)\\
\ \ \ \ penalty = target/z\_bound**2\\
\ \ \ \ assert 0 < slope < 4\\
\ \ \ \ radius = constant/(4-slope)\\
\ \ \ \ assert 1 > penalty*radius\\
\ \ \ \ assert slope > penalty*(constant+2*slope*radius)\\
\ \ \ \ upper = (constant+slope*radius)*(1-penalty*radius)\\
\ \ \ \ print(\textquotesingle N, h, constant, slope, radius, upper, exact slack:\textquotesingle,particles,cap,\\
\ \ \ \ \ \ \ \ \ \ constant,slope,radius,float(upper),target-upper,flush=True)\\
\ \ \ \ assert target-upper > 0\\[4pt]
def main():\\
\ \ \ \ parser = argparse.ArgumentParser()\\
\ \ \ \ parser.add\_argument(\textquotesingle {-}{-}test\textquotesingle,action=\textquotesingle store\_true\textquotesingle,required=True)\\
\ \ \ \ parser.parse\_args()\\
\ \ \ \ branches = [\\
\ \ \ \ \ \ \ \ (\textquotesingle 5.46\textquotesingle, \textquotesingle .544\textquotesingle, None, None),\\
\ \ \ \ \ \ \ \ (\textquotesingle 5.58\textquotesingle, \textquotesingle .564\textquotesingle, \textquotesingle .61\textquotesingle, \textquotesingle 5.46\textquotesingle),\\
\ \ \ \ \ \ \ \ (\textquotesingle 6\textquotesingle, \textquotesingle .64\textquotesingle, \textquotesingle .55\textquotesingle, \textquotesingle 5.58\textquotesingle),\\
\ \ \ \ ]\\
\ \ \ \ for cap, split, limit, prior in branches:\\
\ \ \ \ \ \ \ \ check\_case(6,Fr(11,4),Fr(11,40),Fr(cap),Fr(split),\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ Fr(limit) if limit else None, Fr(prior) if prior else None)\\
\ \ \ \ check\_case(7,Fr(7,2),Fr(3,10),Fr(7),Fr(3,5),None,None)\\
\ \ \ \ print(\textquotesingle PASS all branches\textquotesingle)\\[4pt]
if \_\_name\_\_ == \textquotesingle \_\_main\_\_\textquotesingle:\\
\ \ \ \ main()
}}

\clearpage
\FloatBarrier
{\raggedright

}

\end{document}